\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[textwidth=160mm,textheight=250mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\allowdisplaybreaks
\newcommand{\ind}{\mathbf 1}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\newcommand{\diam}{\operatorname{diam}}

\title[Universal families of Wasserstein barycentres]{Every nonempty compact metrizable convex set occurs as the set of Wasserstein barycentres in every open subinterval of one mixture segment}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{3 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Every nonempty compact metrizable convex set occurs as the set of Wasserstein barycentres in every open subinterval of one mixture segment}}
\newcommand{\Cst}{\mathsf C}
\newcommand{\Di}{\Delta}
\begin{document}
\begin{abstract}
We construct three disjoint smooth closed curves in Euclidean space
whose uniform arclength measures have a unique quadratic Wasserstein
barycentre. Along one straight line of mixtures of the first measure
with a positive smooth density, the barycentre is unique almost
everywhere. Yet every nonempty compact metrizable convex set occurs
up to affine homeomorphism as the entire set of barycentres in
every open subinterval. Each barycentre is a weak limit along the
same line of unique barycentres, even after deleting any null set
of parameters. No interval of positive length admits a continuous selection. The curves may be arbitrarily close to orthogonal
great circles in any fixed finite differentiability norm. More generally any closed graph over a parameter cube
with nonempty convex fibres in the Hilbert cube is realizable by
affine variation of one density. One family works for all positive
weights and all exponents in any prescribed bounded range above
one. Even the directions of variation can be fixed. All $G_\delta$ sets
occur as uniqueness sets on parallel segments of one affine
two-parameter family.
A second construction gives the same conclusions for multimarginal
diameter costs. For $d\ge3$ and the power $\alpha$ of the diameter,
the optimal diagonal measures alone realize all compact metrizable
convex sets on compact metric spaces precisely above
$\log_2(d/(d-1))$. At equality they realize them as exposed faces.
Below the threshold every optimum keeps all common mass on the
diagonal. On the line the last conclusion holds at every arity for
every strictly concave increasing diameter price.
\end{abstract}
\maketitle

\section{A straight line of measures}

Let $Q=[0,1]^{\N}$ have its product topology. A family of compact
convex sets will mean a closed subset $\mathcal G\subseteq B\times Q$
whose fibres $\mathcal G_b$ are nonempty and convex, where
$B=[0,1]^m$. This allows all nonempty compact metrizable convex
sets in locally convex Hausdorff spaces, up to affine homeomorphism.
Indeed, continuous affine functions separate points, and a countable
family suffices by second countability off the diagonal in the square.
Rescale these functions to $[0,1]$.

For Euclidean probability measures $\mu_0,\ldots,\mu_{d-1}$ with compact
support, positive weights $\lambda_i$ of sum one and $p_i>1$ consider
\begin{equation}\label{barycentre}
  \mathop{\rm argmin}_{\nu}\;\sum_{i=0}^{d-1}
           \lambda_i W_{p_i}(\mu_i,\nu)^{p_i},
  \qquad
  W_p(\mu,\nu)^p=\min_{\gamma\in\Pi(\mu,\nu)}
       \int |x-y|^p\,d\gamma(x,y).
\end{equation}
Here $\nu$ ranges over probability measures, $\Pi$ denotes couplings
and a common exponent gives the usual Wasserstein barycentres.
For a tuple $x$ set
\[
 D(x)=\max_{i,j}|x_i-x_j|,\qquad
 C(x)=\min_y\sum_i\lambda_i|x_i-y|^{p_i}.
\]
We give measures the topology of weak convergence. A realization
of $\mathcal G$ is a homeomorphism onto the graph of the indicated
solution sets, preserving $b$ and affine in each fibre.

\begin{theorem}[Affine variation on smooth curves]\label{straight}
Fix $m\ge1$, $d\ge3$ and $1<P<\infty$. There are $d$ fixed disjoint
smoothly embedded circles on a Euclidean sphere of finite dimension,
with fixed strictly positive smooth probability densities relative to
arclength, having the following property.

Every family $\mathcal G$ is realized by the full sets of
barycentres \eqref{barycentre} of the input measures on these circles, changing only
the first input by an affine function of $b$. The new density stays
strictly positive and smooth. One choice of inputs works simultaneously
for all $1<p_i\le P$ and all positive weights. The joint plans minimizing
the integral of $C$ are the same for all these choices and also realize
$\mathcal G$. In a second such construction the full sets of optimal
plans realize $\mathcal G$ for all diameter costs $D^\alpha$,
$0<\alpha\le P$.

In both constructions the fixed reference inputs may be uniform
arclength measures and have a unique solution. One may use ambient
dimension $35\binom d2+3d$ and take the curves as close in $C^r$ as
desired to great circles in mutually orthogonal planes, for any
given finite $r$.
The variation of density can be made arbitrarily small in any prescribed
finite number of uniform derivative norms. For fixed costs the resulting
solutions may all be taken arbitrarily close to the reference solution
in the weak topology.
\end{theorem}

In particular the parameter may describe ordinary mixtures
$(1-b)\mu^0+b\mu^1$ on one circle. There is no growth in the
ambient dimension with the complexity of the prescribed set or
the number of parameters. The circles are embedded copies of $S^1$.
Smoothness on a curve differs from absolute continuity in the
ambient space.

\begin{cor}[One segment]\label{arc}
There are three such uniform arclength measures and a single affine variation of
one of them with a unique $W_2$ barycentre at zero such that in
every interval $(0,\epsilon)$ every nonempty compact metrizable
convex set occurs as the entire set of barycentres, up to affine
homeomorphism. On parameter cubes the sets of uniqueness possible
for these variations are precisely the $G_\delta$ sets.
The same assertions hold simultaneously over the weights and
exponents of Theorem~\ref{straight}, and separately for diameter costs.
\end{cor}

Theorem~\ref{dense} strengthens the first assertion to every open
subinterval, with every optimizer recovered as a limit of unique
ones. As a different example, uniqueness can hold precisely at the irrational parameters.
One may also obtain a graph with no continuous selection, by prescribing
the singleton $0$ on the left of $1/2$, the singleton $1$ on the
right and the interval joining them at $1/2$.

The classical relation of barycentres to multimarginal transport,
and uniqueness under regularity hypotheses, are developed by
Agueh and Carlier \cite[Propositions 3.5 and 4.2]{AC} for $p=2$
and by Brizzi, Friesecke and Ried \cite{BFR} for common $p>1$.
We give the reduction needed for arbitrary compact supports directly.
The result here concerns the range of solution sets for singular inputs
under affine variation, including the topology of their whole graph.

The proof uses two features of diameter costs. At a positive distance
level, sets of mutually incident rows can prescribe all mass
constraints of a convex set. At zero, a common part of the marginals
may already determine the entire optimum. We first determine when
the common part must stay fixed, then realize arbitrary rational
polytopes and compact convex sets. A final construction uses two
small arcs with a preferred pairing. The amount left unpaired
measures the absolute value of an affine function. Successive
averages over equally spaced rotations make this amount available
to the other marginal constraints. This proves
Theorem~\ref{straight}. Theorem~\ref{parallel} then gives a single
family realizing every prescribed graph on parallel slices.

\section{Optimal and maximal couplings}\label{basic}

Let $M$ be a complete separable metric space with distance $r$. For $d\ge2$ and finite nonnegative Borel measures $\mu_1,\ldots,\mu_d$ of equal mass set
\[
 \Cst_f(\mu_1,\ldots,\mu_d)
   =\min_{\pi_i=\mu_i}\int f(D(z))\,d\pi(z),\qquad
 D(z)=\max_{i,j}r(z_i,z_j).
\]
Here $\pi$ is a positive measure on $M^d$ with coordinate marginals $\pi_i$. Our price $f:[0,\infty)\to[0,\infty)$ is continuous, nondecreasing, concave and positive away from $f(0)=0$. The marginals have finite $f(r(o,\cdot))$ moment for one basepoint $o$.

Write $\nu=\bigwedge_i\mu_i$ for the greatest measure dominated by each marginal, obtained by taking the minimum of the densities relative to their sum. A coupling is \emph{maximal} when its restriction to the diagonal equals $\Di_*\nu$, where $\Di(v)=(v,\ldots,v)$. Existence of a maximal optimum is equivalent to cancellation,
\begin{equation}\label{cancel}
     \Cst_f(\mu_1,\ldots,\mu_d)=\Cst_f(\mu_1-\nu,\ldots,\mu_d-\nu).
\end{equation}
Indeed the plan on the right can be augmented by the common diagonal, and that diagonal can be removed from a maximal plan. In particular when cancellation holds for all inputs the value depends only on the differences $\mu_i-\mu_d$. These specify the residual marginals uniquely by pointwise subtraction of the minimum density.

\begin{theorem}[The line]\label{line}
On the real line cancellation holds for every price as above and every $d$. For strictly concave $f$, every optimum is maximal. In that case addition of the common diagonal gives an affine bijection from the optimal plans for the residual marginals to all optimal plans for the original marginals.
\end{theorem}

\begin{theorem}[Sharp metric criterion]\label{metric}
Fix $d$. On all complete separable metric spaces, cancellation for every input holds if and only if
\begin{equation}\label{scale}
                   (d-1)f(2s)\le d f(s)\qquad(s>0).
\end{equation}
Every optimizer is maximal on all these inputs if and only if all the inequalities are strict. Thus for power costs the transition is at
\[
                        \alpha_d=\log_2\frac{d}{d-1}.
\]
In particular the square-root price forces maximality for two and three marginals on every space. Four suffice to defeat cancellation.
\end{theorem}

Theorems~\ref{whole} and~\ref{onecurve} describe how all compact
metrizable convex sets of optimizers occur along analytic parameter families.
The geometric construction starts in Theorem~\ref{compact}. On one compact space with fixed nonatomic marginal supports, as a single marginal varies, the optimal diagonal measures realize every compact metrizable convex set above the threshold and every such set as an exposed face at the threshold. The full optimal sets are universal even for disjoint supports in fixed Euclidean dimension. Theorem~\ref{restore} describes the order structure responsible for the distinction at equality.

Theorem~\ref{criterion} below gives a test for each individual finite space, uniform over the number of marginals. Theorem~\ref{universal} shows what can happen above the threshold. Even the set of possible diagonal parts of minimizing plans can have arbitrary rational polytope geometry.

For two marginals the metric cost admits cancellation by the triangle inequality. Gangbo and McCann \cite[Sections 5--6]{GM} treat the immobility of common mass for strictly concave distance costs in Euclidean space. For vector-valued transportation duality see Ciosmak \cite{Cio}. The difference-of-marginals transport in \cite[Theorem 1]{E} leads to a question for any number of marginals. If one adds a measure at every coordinate and then optimizes, can one save by using the added mass away from the diagonal? In particular, a tuple costing the square root of its diameter may encode differences of marginals even when the individual marginals are infinite. The proofs below control the whole set of dual contacts in this setting.

\section{A missing coordinate at each point}

We recall a duality fact to make explicit why contacts from different plans can be compared. Call a family $u_1,\ldots,u_d$ feasible when
\[
                         \sum_i u_i(z_i)\le f(D(z))
                             \qquad (z\in M^d).
\]
A contact is a tuple with equality. We call it proper if $D(z)>0$.

\begin{lemma}[Common contacts]\label{dual}
There are feasible continuous potentials with $\sum_i\int u_i\,d\mu_i=\Cst_f(\mu)$. Every optimal plan is concentrated on their contacts. If for every $v\in M$ there is a coordinate $i$ for which no proper contact has $z_i=v$, every optimum is maximal.
\end{lemma}
\begin{proof}
The minimum exists by tightness of the set of couplings, closedness under weak limits and lower semicontinuity. It is finite by the moment assumption. Suppose the common total mass is positive. The distance $r_f=f\circ r$ is a metric by subadditivity and the cost changes by at most $r_f(x,y)$ under replacement of one coordinate $x$ by $y$.

Map each site to a nearest point in the first $n$ members of a dense list starting with $o$, breaking ties by index. The sum of the mean $r_f$ errors tends to zero by dominated convergence. The finite optimal values converge to the original one by pushing plans forward and lifting them by independent conditional sampling inside the cells. Take finite dual optimizers by linear programming duality. Replace each potential by $\widetilde u_i(x)=\max_w(u_i(w)-r_f(w,x))$ over finite sites $w$. These functions dominate the old ones at the sites and are $1$-Lipschitz for $r_f$. Choosing the maximizing sites $w_i$ gives
$\sum_i\widetilde u_i(x_i)\le f(D(w))-\sum_i r_f(w_i,x_i)\le f(D(x))$.
Thus the finite objective is retained by weak duality. Normalize all but the last to vanish at $o$ by shifts of total zero. The last value at $o$ is bounded by the finite objective and moment bounds. Pass to a subsequence on the dense list and hence pointwise, using the common Lipschitz bound. Integration against the original marginals changes the finite objectives by a vanishing error and passes to the limit by dominated convergence. This proves duality. For zero mass take zero potentials.

Every optimum has zero integrated slack. If $\pi$ is optimal, exhaust its off-diagonal contact part up to null sets by countably many compact sets. The projections in each coordinate are then carried by Borel sets whose $d$-fold intersection is empty under the hypothesis. Their greatest common submeasure is zero. Removing the diagonal part subtracts it from the common marginal measure as well, proving maximality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{line}]
Suppose $f$ strictly concave. Fix feasible potentials and suppose there is a point, translated to zero, occurring in every coordinate among proper contacts. Choose one such contact per coordinate and take the closed intervals spanned by their entries. For an interval $I$ containing zero put
\[
 g_i(I)=\sup_{t\in I}u_i(t)-u_i(0),\qquad
 \sigma=-\sum_i u_i(0)\ge0.
\]
We have $\sum_i g_i(I)\le f(|I|)+\sigma$ by taking independent suprema. Equality holds on a chosen span and $g_i(I)=0$ whenever the corresponding contact has entry zero at $i$. Each gain is nonnegative and monotone in $I$.

Retain the distinct inclusion-minimal spans. For each coordinate its gain still vanishes on at least one retained span. Order them as
\[
              I_j=[-l_j,r_j],\qquad l_1<\cdots<l_k,\quad r_1>\cdots>r_k.
\]
One span alone is impossible by positivity of the price. For a fixed coordinate the gains decrease and then increase, since they are the maximum of the gains on the left and right half intervals, one nondecreasing and the other nonincreasing. In fact on either side of a zero only one half can contribute. Consequently
\[
   \sum_{j=1}^k g_i(I_j)
    =\sum_{j=1}^{k-1}\max\{g_i(I_j),g_i(I_{j+1})\}
    =\sum_{j=1}^{k-1}g_i(I_j\cup I_{j+1}).
\]
Summing gives
\[
     \sum_{j=1}^k f(l_j+r_j)+\sigma
             \le\sum_{j=1}^{k-1} f(l_{j+1}+r_j).
\]
But strict concavity gives for $j<k$
\[
 f(l_{j+1}+r_j)-f(l_j+r_j)
       < f(l_{j+1}+r_k)-f(l_j+r_k).
\]
The right side telescopes to $f(l_k+r_k)-f(l_1+r_k)$ upon summation. This contradiction proves the contact exclusion, hence the strict case by Lemma~\ref{dual}. For a general price add $\epsilon(1-e^{-s})$ to $f(s)$. The costs change uniformly by at most $\epsilon$ per unit of mass. Pass to the limit in \eqref{cancel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{metric}]
Again suppose there is a point $v$ occurring in every coordinate of proper contacts $z^{(i)}$ with $z_i^{(i)}=v$. Choose a contact of least diameter $s$, say $z^{(1)}$. For $j\ne1$ replace entry $j$ of $z^{(j)}$ by $z_j^{(1)}$. The diameter increases by at most $s$. Writing $t=D(z^{(j)})$, feasibility and concavity give
\[
     u_j(z_j^{(1)})-u_j(v)\le f(t+s)-f(t)\le f(2s)-f(s).
\]
Summing yields $f(s)+\sigma\le(d-1)(f(2s)-f(s))$ with $\sigma=-\sum u_i(v)\ge0$. Thus strict inequality in \eqref{scale} gives contact exclusion. For the weak version perturb by the bounded price $\epsilon(s/(1+s))^\beta$ with $0<\beta<\alpha_d$, which satisfies the strict criterion by itself. Pass to the limit as before.

Conversely use a star with center $v$ and leaves $b_i$, all radii $s$ and all leaf distances $2s$. Give marginal $i$ one unit at each site except $b_i$, and none at $b_i$. The common measure is a unit atom at $v$. In a maximal coupling the residual tuples involve at least two leaves, so the total cost is $(d-1)f(2s)$. Alternatively take the $d$ tuples with entry $i$ at $v$ and all other entries at $b_i$, one for each $i$. These cost $df(s)$. This proves necessity of \eqref{scale} and excludes the strong assertion at equality. The same finite obstruction works for every power above $\alpha_d$, including powers greater than one.
\end{proof}

\begin{cor}[Contacts for singular transports]\label{singular}
On the line with a strictly concave price, the coordinate projections of the proper contact set of any continuous feasible potentials have empty common intersection. This holds also on a general metric space under strict \eqref{scale}. Hence even a measure on proper contacts with infinite marginal masses admits no nonzero common marginal submeasure on the line.

In particular this holds simultaneously for the optimizers of the invariant transport in \cite[Theorem 1]{E} coupled to the same maximizing potential, for any finite number of competing scores.
\end{cor}
\begin{proof}
The contact arguments used no marginal measures. On the line the proper contact set is a countable union of compact sets, so its projections are Borel. For the last assertion use $u_i=-U_i$ in the notation of \cite{E}. The potential inequality is precisely feasibility for $f(s)=4\sqrt s$, and the contact identity there gives concentration.
\end{proof}

\section{A test simultaneous in the number of marginals}

For finite $M$, put $N_v=M\setminus\{v\}$ and $c_v(S)=f(\diam(S\cup\{v\}))$ for $S\subset N_v$. Consider numbers $\delta\ge0$ and nonnegative weights $b_T$ on the nonempty subsets of $N_v$, some positive, satisfying
\begin{align}
 \sum_{T:T\cap S\ne\varnothing} b_T &\le c_v(S)+\delta
                  &&(S\subseteq N_v),\label{coverage}\\
 b_T>0 &\ \Longrightarrow\
   \text{some nonempty } S\subseteq N_v\setminus T\text{ has equality in \eqref{coverage}.}
                                                        \label{witness}
\end{align}
These conditions amount to finitely many linear feasibility tests by enumerating supports and tight sets. The left side is a weighted coverage function.

\begin{theorem}[All arities]\label{criterion}
For a finite space the following assertions hold.
\begin{enumerate}
\item Some optimum fails to be maximal for some number of marginals if and only if \eqref{coverage}--\eqref{witness} are feasible at some $v$.
\item Cancellation fails for some number of marginals if and only if these tests are feasible with $\delta>0$.
\end{enumerate}
In either case a witness requires at most $1+\binom{n-1}{\lfloor(n-1)/2\rfloor}$ marginals on an $n$-point space. The tests use only the prices of finite sets, so they work as well for any inclusion-monotone price on sets vanishing precisely on singletons.
\end{theorem}
\begin{proof}
Suppose there is a nonmaximal optimum. At some $v$ all its off-diagonal marginals are positive. Use optimal dual potentials $u_i$ from finite linear programming and $\delta=-\sum_i u_i(v)$. The gains
\[
           \max_{x\in S\cup\{v\}}u_i(x)-u_i(v)
\]
sum to a quantity bounded by $c_v(S)+\delta$. For each $i$ a proper contact with $i$th entry $v$ gives a nonempty tight set $S_i$ on which this gain is zero, by discarding $v$ from its set of entries. Decompose each gain into positive level increments of $(u_i-u_i(v))_+$ times indicators that $S$ meets the corresponding upper level set $T$. Each such $T$ avoids $S_i$. Summing gives the test and some weight is positive by tightness.

If cancellation fails, put $\lambda_i=\mu_i-\nu$ and consider $\lambda_i+t\nu$ with $0<t<1$. For sufficiently small $t$ its optimal value is strictly greater than the value at $t=1$, by a dual lower bound using optimal potentials at $t=0$. For potentials optimal at this $t$, comparison with $t=1$ gives
$\sum_v\nu(v)\sum_i u_i(v)<0$. At some $v$ charged by $\nu$ we have $\delta>0$. Here the diagonal is forbidden by strict slack and all marginals are positive. The preceding argument applies.

Conversely divide the sets $T$ of positive weight into inclusion chains. In each chain $j$ form
$u_j=\sum_{T\text{ in chain }j} b_T\ind_T$.
Its maximum on a set is the sum of the maxima of the summands by nesting. Use one further coordinate with potential $u_0(v)=-\delta$ and $u_0(x)=-\delta-\sum_T b_T$ for $x\ne v$. This family is feasible by \eqref{coverage} if coordinate zero equals $v$ and by nonpositivity of the sum otherwise.

For each chain take a nonempty tight set $S$ missing its largest member. Set coordinate zero to $v$ and maximize every other potential separately on $S\cup\{v\}$, setting the chosen chain coordinate to $v$. This gives a proper contact by monotonicity and tightness. Use a unit of mass on each such tuple. The resulting plan is optimal for its own marginals, has a positive common part at $v$ and has no diagonal. If $\delta>0$ no maximal plan can attain the value, by the strict diagonal slack at $v$.

For the bound, partition the Boolean lattice on $n-1$ elements into saturated chains whose first and last sizes sum to $n-1$. Inductively lift a chain $T_l,\ldots,T_r$ by appending $T_r$ with the new element adjoined. Use a second chain consisting of $T_l,\ldots,T_{r-1}$ each with the new element, omitting an empty chain. Each resulting chain meets the middle layer once. Restrict these chains to the positive weights.
\end{proof}

\section{What can be hidden in the common mass?}

There are three polytopes in the finite problem. We may fix the marginals and retain all optimal plans, or retain only their diagonal measures. We may also specify just marginal differences. Given differences $\lambda_i-\lambda_d$ where $\bigwedge_i\lambda_i=0$, in the latter problem minimize the cost over measures off the diagonal with these differences. Their marginals necessarily have the form $\lambda_i+\rho$ with $\rho\ge0$. We call $\rho$ their common part. Costs are positive off the diagonal, so in this finite problem an optimum exists and the optimal set is bounded.

We use finite nonnormalized measures to state integral results. A realization of $P\subseteq[0,1]^k$ is an affine bijection onto the stated polytope, integral affine in both directions. Thus the correspondence preserves the lattice points in every integral dilation. Where a plan is recovered from its diagonal, it is only among optimal plans with the given data.

\begin{theorem}[Universal optimal sets]\label{universal}
Here concavity is unnecessary. Let $d\ge3$. Every nonempty rational polytope $P\subseteq[0,1]^k$ admits the following realizations on finite metric spaces with distances $1,2$ between distinct points.
\begin{enumerate}
\item For $f(2)>f(1)>0$, the whole optimal plan polytope, with disjoint marginal supports and integral masses on those supports, realizes $P$. The same polytope is obtained with only the differences fixed.
\item If $(d-1)f(2)>df(1)>0$, the possible diagonal measures of optimal plans realize $P$. Each optimal plan is recovered from its diagonal. With only the differences fixed, the possible common parts of optimal off-diagonal plans also realize $P$ and determine their plans.
\end{enumerate}
The instances have polynomial size for fixed $d$ from an inequality description of $P$. For strictly increasing prices the first assertion also holds on finite Euclidean sets. Allowing rational affine bijections, the first assertion admits uniform probability marginals on their respective supports. In the second assertion positive common off-diagonal mass strictly decreases the minimum in comparison with the residual marginals alone.
\end{theorem}

For power costs the second assertion holds above $\alpha_d$. Below the threshold the diagonal is fixed, even when the set in the first assertion is arbitrarily complicated. For two coordinates ordinary finite transportation with integral data has integral optimal vertices by the bipartite flow formulation. Thus even a singleton rational point with a nonintegral coordinate separates two coordinates from three.

For the convex geometry of symmetric three-site plans, and the failure of the Monge ansatz for three marginals, see Friesecke \cite{Fr}. In Theorem~\ref{compact} the entire optimal set can be prescribed while every optimum splits mass almost everywhere. The universality of three-way line-sum transportation polytopes is due to De Loera and Onn \cite{DO}. The data here consist of one-site marginals and a metric diameter objective. In the second construction even the part of the plan on which the objective vanishes carries the entire polytope. We include the required encoding to control unwanted tuples and the recovery of all variables.

\begin{lemma}[Incidence equations]\label{incidence}
Every $P$ above is realized by
\begin{equation}\label{rows}
                 x_v\ge0,\qquad \sum_{v\sim j}x_v=B_j
                       \quad\text{for every row } j.
\end{equation}
Here $1\le B_j\le H$ are integers for some common bound $H$. The rows have $d$ colors, with each variable occurring once in each color. Rows have at most three entries. The graph on rows joining two different colors when they share a variable has the following property. Each clique with one vertex of each color comes from a unique variable.
\end{lemma}

\begin{proof}
Start with three colors. Clear denominators row by row and move negative terms to the opposite side. Enforce the cube bounds by $x+x'=1$ with nonnegative variables. Compute the nonnegative linear forms, including constants, by addition using binary doubling for integer coefficients. Use a constant one fixed by a singleton equation. A zero can be fixed by adjoining it to that one in another equation with right side one. Insert a nonnegative slack in each comparison, so only additions and equalities are needed. Choose an integer $H\ge1$ bounding every intermediate result on feasible inputs, for example one plus twice the largest sum of absolute cleared coefficients including constants. Introduce $\bar z$ by $\bar z+z=H$ as needed. Then $x+y=z$ means $x+y+\bar z=H$, with the analogous two-term equation for equality. All auxiliary values are uniquely determined integral affine functions, and coordinate projection inverts the construction. It has polynomial size. Include a singleton even for a description having no variables.

We now arrange the incidence property. Make three copies of every equation, in distinct colors $0,1,2$ modulo three. At each original occurrence $p$ of a variable use three separate variables $X_{p,c}$, one for each copy of its equation, and add two further variables $Y_{p,+},Y_{p,-}$. For each $c$ insert
\[
         X_{p,c}+Y_{p,+}=H\quad\text{in color }c+1,\qquad
         X_{p,c}+Y_{p,-}=H\quad\text{in color }c-1.
\]
In the first equation with $c=0$ use instead $Y_{p',+}$, where $p'$ is the next occurrence of the same original variable in cyclic order. Every new variable occurs once in each color. At a single occurrence the unmodified links still connect all five variables, giving the same value at all three $X$'s and its complement at both $Y$'s. The modified links identify these values around the cycle. This verifies the affine and integral assertions.

Any two new variables share at most one equation. There cannot be three variables sharing distinct equations pairwise. Three $X$'s could only share the same original row copy, and two $Y$'s never meet. Two $X$'s joined to the same $Y$ have different primary colors, so cannot also share a primary equation. Thus a triangle on rows comes from one variable, unique since two variables cannot share two equations. For $d>3$ duplicate the entire first color class in each further color. Each additional member of a transversal clique is forced by its triangle with the second and third colors. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{universal}, first assertion]
Use the row graph in Lemma~\ref{incidence}, assigning distance one on edges and two on other distinct pairs. Such distances always define a metric. On rows of color $i$ place the mass $B_j$ in marginal $i$ only. All marginals have equal total mass $T=\sum_v x_v$ by \eqref{rows}. A plan supported on transversal cliques has minimum possible cost $Tf(1)$, and all optimal plans are of this type since $f(2)>f(1)$. By the lemma their masses are precisely the variables in \eqref{rows}.

For the difference problem give coordinate $i$ potential $f(1)/d$ at sites of its own color and $-f(1)/(d(d-1))$ elsewhere. The sum at a single site is zero. The family is feasible and proper contacts are precisely the ordered transversal cliques with matching colors. The integrated potential sum is fixed by differences alone, proving the assertion.

For Euclidean realizations the same proof only needs the cost of a nonedge to exceed that of an edge. Replace nonedge lengths by $1+\epsilon$. For the squared distance matrix $L$ and the orthogonal projection $J$ off constants, $-JLJ/2$ restricts to half the identity on the range of $J$ at $\epsilon=0$. Thus it is positive semidefinite for sufficiently small positive $\epsilon$. It is a Gram matrix with the desired distances by testing it on differences of basis vectors. For polynomial bit length one may take $\epsilon=1/(10N)$ for $N$ sites since the change of $L$ has norm at most $N(2\epsilon+\epsilon^2)<1$.

For uniform data use the uncolored part of the proof of Lemma~\ref{incidence}, rescaling every variable and right side by $1/H$. The resulting equations have right sides one or $1/H$. A constant $q=1/H$ is enforced with unit right sides by computing $Hq$ with addition and doubling and setting the result to one. All intermediate values are at most one, so additions use complements to one. Replace right sides $1/H$ by equality to $q$ using the same gates, splitting any three-term sum by one intermediate addition. Apply the color construction with bound one. Each row now carries mass one, and dividing all measures by their common mass gives uniform probability marginals. This variant preserves affine geometry over the rationals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{universal}, second assertion]
Use the bipartite incidence graph with vertices the variables $v$ and the rows $j$. For each incidence $e=(v,j)$ with row color $c$, let $h=h(c)$ be its cyclic successor among the colors. Create $d-2$ private sites $p_{e,i}$ for $i\ne c,h$. Complete $v,j$ and these sites to a clique. Use only these edges, again giving distance one on edges and two on other distinct pairs. Every clique with at least two vertices lies in one of the displayed cliques, since the underlying incidence graph is bipartite and the private sites have no other neighbors.

Rescale cost so $f(1)=d-1$. Thus $f(2)>d$. Use potentials summing to zero at each site as follows.
\begin{itemize}
\item At every $v$ all entries vanish.
\item At $j$ use $1$ for $h$, zero for $c$ and $-1/(d-2)$ for all other entries.
\item At $p_{e,i}$ use $1$ for $i$ and $-1/(d-1)$ otherwise.
\end{itemize}
A tuple of diameter two has strict slack since the potential sum is at most $d$. On an incidence clique the coordinate maxima are one for all but $c$, with maximum zero for $c$. It follows that the potentials are feasible and the proper contacts have precisely the form
\begin{equation}\label{atom}
     z_h=j,\qquad z_i=p_{e,i}\ (i\ne c,h),\qquad z_c\in\{j,v\}.
\end{equation}
The private sites will record the total mass of each incidence without prescribing any tuple mass.

Take full marginals as in the table, with all omitted entries zero.
\[
 \begin{array}{c|l}
    p_{e,i}& H\text{ in coordinate }i\\
    j & H\deg(j)\text{ in coordinate }h,\quad H\deg(j)-B_j\text{ in coordinate }c\\
    v & H\text{ in every coordinate.}
 \end{array}
\]
For $x$ solving \eqref{rows}, place mass $x_v$ on the contact using $v$ of every incidence at $v$, and mass $H-x_v$ on the other contact of that incidence. Add diagonal mass $H-x_v$ at $v$. These are the prescribed marginals because $v$ occurs once per color. This plan has zero slack.

Conversely in any optimum the private marginals force each incidence to carry total mass $H$. The diagonal is possible only at the variable sites. At such a site the common deficit from $H$ after subtracting the diagonal forces a single value $x_v$ on all the contacts using it. The center marginals give \eqref{rows}. Thus the diagonal identifies the entire plan by integral affine formulas.

For differences alone omit all diagonal masses. The same potentials certify optimality. In any optimal off-diagonal plan the marginal differences determine the full marginals at private and row sites because at least one specified coordinate is absent there in all proper contacts. At $v$ the differences force the contact masses using it to be equal. We recover the same equations. The total common off-diagonal mass is $\sum_v x_v=T>0$, so cancellation fails strictly. The sizes and the bit lengths have the asserted bounds.
\end{proof}

\section{Integer scales}

For a finite tuple of integral marginals let $S$ consist of the nonnegative integers $m$ for which an integral plan is optimal among real plans with the marginals multiplied by $m$. These sets are additive by homogeneity. For a rational polytope the corresponding set consists of those $m$ for which $mP$ contains a lattice point.

\begin{cor}[All additive sets of scales]\label{scales}
For three or more coordinates and $f(2)>f(1)>0$, every nonzero additive submonoid of $\Z_{\ge0}$ occurs as $S$ for a space with distances one and two. If $(d-1)f(2)>df(1)$ it also occurs as the set of scales at which an optimal diagonal measure has integral masses, simultaneously and for the same data as $S$.
\end{cor}
\begin{proof}
Every such monoid has finitely many positive generators $a_1,\ldots,a_k$. Take its smallest positive member and the smallest member in each represented residue class modulo that member, omitting zero. Apply the corresponding assertion of Theorem~\ref{universal} to the simplex
\[
                   \{x\ge0:\ \sum_j a_j x_j=1\}.
\]
Integral dilation points encode precisely the desired scales. The diameter criterion for the second assertion already implies $f(2)>f(1)>0$.
\end{proof}

\section{A gap in uniformly convex spaces}

Even an arbitrarily high dimensional Euclidean space obeys a strictly better bound than an unrestricted metric space. We use the modulus of convexity in the form
\[
 \|x\|,\|y\|\le 1,\quad \|x-y\|\ge t
   \quad\Longrightarrow\quad \|(x+y)/2\|\le 1-\eta(t),
                    \qquad 0<t\le2,
\]
with $\eta(t)>0$. All Hilbert spaces share $\eta(t)=1-\sqrt{1-t^2/4}$.

\begin{theorem}[A dimension-free gap]\label{gap}
For $d\ge3$ and any fixed modulus $\eta$ there is $\epsilon(d,\eta)>0$ such that on every complete separable subspace of every normed space with this modulus, every optimum for the diameter power $0<\alpha\le\alpha_d+\epsilon(d,\eta)$ is maximal.
\end{theorem}
\begin{proof}
Otherwise by Lemma~\ref{dual} there are examples of feasible potentials with proper contacts through a common point in all coordinates for exponents $\alpha\to\alpha_d$ from above. We can take $\alpha<1$. Translate the common point to zero, choose one contact per coordinate and normalize the least diameter to one by scaling the potentials accordingly. In row $i$ write the contact as $(x_{i1},\ldots,x_{id})$, with $x_{ii}=0$, diameter $t_i$, and $t_1=1$. Quantities vary along the sequence. Set $g_{ij}=u_j(x_{ij})-u_j(0)$ and $\sigma=-\sum_j u_j(0)$. Comparison with row $j$ by replacing its $j$th entry gives
\[
  \sum_{j\ne i}g_{ij}=t_i^\alpha+\sigma,\qquad
  g_{ij}\le (t_j+t_i)^\alpha-t_j^\alpha.
\]
For row one each upper bound is at most $2^\alpha-1\to1/(d-1)$. Hence $\sigma\to0$ and each row-one upper bound tends to $1/(d-1)$. Strict decrease of $(t+1)^{\alpha_d}-t^{\alpha_d}$ on $[1,\infty)$ forces $t_j\to1$ for all $j$. Repeating the summation in each row gives $g_{ij}\to1/(d-1)$ for all $i\ne j$.

Selecting any off-diagonal entry in each column now gives a tuple of diameter tending to two. Indeed its potential sum tends to $d/(d-1)=2^{\alpha_d}$, and all norms are at most $1+o(1)$. In particular, select $x_{ij}$ in column $j$ and use row $j$ for all other columns. Some entry of row $j$ must be at distance tending to two from $x_{ij}$, passing to a subsequence fixing all these choices. Every off-diagonal norm therefore tends to one. By the modulus applied to the first vector and the negative of the second, normalized by the largest row diameter, the sum of such a pair tends to zero in norm.

No two distinct rows $i,k$ can contain asymptotically equal off-diagonal vectors. Otherwise a common vector up to $o(1)$, say $w$, would lie within $1+o(1)$ of both $x_{ik}$ and $-x_{ik}$, by the preceding pairing and the row diameters. The vectors $w+x_{ik}$ and $w-x_{ik}$ then have distance tending to two and midpoint of norm tending to one, contradicting the modulus.

It follows that if $x_{ij}$ and $x_{kl}$ are asymptotically opposite, then $k=j$ and $i=l$. Indeed row $j$ already contains an asymptotic opposite to $x_{ij}$, and the reverse argument applies to row $l$. Finally select the entries $x_{i,i+1}$ with indices cyclic modulo $d$. This selection uses each column once and contains no reversed pair. Yet its diameter tends to two, so on a subsequence it contains an asymptotically opposite pair. This contradiction proves the result.
\end{proof}

The geometric hypothesis matters. The $d$ coordinate vectors of $\ell_1^d$ and the origin give the sharp star of Theorem~\ref{metric}, as do any $d$ distinct cube vertices and the origin in $\ell_\infty^k$ for $2^k\ge d$.

\begin{question}[The Euclidean threshold]\label{euclidean}
For $d\ge3$ and $k\ge2$, what is the largest $\alpha\in(0,1]$ for which cancellation holds for all marginals in $\R^k$ at price $s^\alpha$?
\end{question}

Theorem~\ref{gap} gives a strict improvement on the metric bound. For $k\ge d-1$ the construction in Theorem~\ref{metric} using the center and the vertices of a regular simplex of circumradius one gives the necessary inequality
\[
        (d-1)(2d/(d-1))^{\alpha/2}\le d.
\]
The union-of-spans argument shows how order can prevent this kind of obstruction entirely.

\section{The critical exponent and the topology of the diagonal}

We now allow an arbitrary compact metrizable convex set $K$ in place of
a rational polytope. A realization in the rest of the paper means an
affine homeomorphism. Spaces of measures carry the topology of weak
convergence, unless specified otherwise. Write $\lambda(\pi)$ for the
diagonal measure of a plan, identified with a measure on $M$, and put
\[
 \mathcal D=\{\nu-\lambda(\pi):\ \pi\text{ optimal}\}.
\]
The order on measures is domination. We first describe a constraint on
the geometry of this convex set that holds right at the transition.

\begin{theorem}[Continuity and free restoration]\label{restore}
Under the hypotheses of Section~\ref{basic}, suppose $f(t)/t\to\infty$ as
$t\downarrow0$. On the set of optimal plans the diagonal map is
continuous, even with setwise convergence of the diagonal measures as
target. In particular $\mathcal D$ is compact in the weak topology.

For $d\ge3$ and $f(t)=t^{\alpha_d}$ the set $\mathcal D$ is a lower
set. From any optimum, every submeasure of its missing common mass can
be restored to the diagonal, with no other change to the diagonal and
no increase of cost.
\end{theorem}

\begin{proof}
Take $\pi^n\to\pi$ optimal, fix the potentials of Lemma~\ref{dual}, and
pass to a subsequence with $\lambda(\pi^n)\to\lambda$. Such a
subsequence exists by domination by $\nu$. Under this domination
weak convergence implies setwise convergence by continuous approximation
in $L^1(\nu)$. Let $\rho^n$ be the off-diagonal part and
$\rho=\pi-\Di_*\lambda$ its weak limit. Take a countable union $C$ of
compact sets of proper contacts carrying every $\rho^n$. The intersection
$E$ of the $d$ coordinate projections of $C$ is Borel. The diagonal
part of $\rho$ is carried by $E$, since each projection of $\rho^n$
converges setwise to the corresponding projection of $\rho$.

At $v\in E$ choose for each $i$ a contact of diameter $t_i>0$
with $i$th entry $v$. For every $x$ within distance $s$ of $v$,
replacing that entry shows
\[
 u_i(x)-u_i(v)\le f(t_i+s)-f(t_i)\le s f(t_i)/t_i .
\]
Thus no contact of sufficiently small positive diameter $s$ through
$v$ is possible, by summing and using $\sum_i u_i(v)\le0$.
Let $E_k$ be the intersection of $E$ with the first projection of
$C\cap\{D\le1/k\}$. These Borel sets decrease to the empty set. Then
\[
 \int\ind_E(z_1)(1-kD(z))_+\,d\rho^n(z)\le\mu_1(E_k).
\]
Pass to the limit in $n$ by continuous approximation in $L^1(\mu_1)$,
then in $k$. This excludes any diagonal part of $\rho$, proving
$\lambda=\lambda(\pi)$. The compact metrizable source and domination
give the asserted continuity.

Now consider the critical power. At a point $v$ appearing in each
coordinate of proper contacts, choose one such row per coordinate, as
in the proof of Theorem~\ref{metric}. The comparison with the shortest
row has equality at every step. The sum of the potentials at $v$ is zero,
all row diameters are the same $s$ by strict concavity, and each row
contains $v$ just once. For the last assertion repeat the comparison
taking that row as shortest. Each of its other coordinates gains
$f(s)/(d-1)>0$ over the value at $v$.

Delete the distinguished $v$ in each of these $d$ rows. In each column
there are now $d-1$ entries. Independently reorder each column to obtain
$d-1$ tuples. All have diameter at most $2s$, so their combined cost
is at most $(d-1)f(2s)=d f(s)$. Together with one diagonal tuple at $v$
their column sums of potentials are unchanged. Hence each of the $d-1$
tuples must have diameter $2s$. In particular the exchange adds no
unintended diagonal.

Let $\sigma\le\nu-\lambda(\pi)$. Disintegrate the off-diagonal plan
in each coordinate $i$ given its value $v$. For $v$ distributed with
measure $\sigma/d$ take the product of the $d$ conditional laws.
The sum of the resulting row measures is dominated by the off-diagonal
plan, since each is bounded by $1/d$ times that plan. The exchange,
using the order of row indices, is measurable and restores $\sigma/d$.
Repeat on the new plan with the outstanding target. Its mass decreases
geometrically, and the total variation changes are summable, each bounded
by twice the mass of the target at that step. The limit has the prescribed
diagonal and marginals and is optimal by lower semicontinuity.
\end{proof}

\begin{cor}[Exclusion of a disk]\label{disk}
At or below $\alpha_d$, for $d\ge3$, the set of optimal diagonal measures
cannot be affinely isomorphic to a closed two-dimensional disk.
\end{cor}
\begin{proof}
Only equality needs consideration. If $\mathcal D$ has dimension two,
its linear span has dimension two since $0\in\mathcal D$. The average of
two linearly independent members dominates positive multiples of both
and cannot charge three disjoint sets of positive measure. Otherwise
the restrictions give three independent members by Theorem~\ref{restore}.
Thus this average is supported on two atoms. All members lie in their
span. Vanishing of one atom exposes a nontrivial proper segment, which
a disk does not have.
\end{proof}

\section{All compact convex sets on fixed supports}

Give the Hilbert cube $Q$ a compatible product metric.
Let $\mathcal K$ be the space of its nonempty compact convex subsets
with the Hausdorff metric and Minkowski convex combinations. The embedding by affine functions in the introduction allows every nonempty compact metrizable convex set as an element of $\mathcal K$.

\begin{theorem}[Universal families]\label{compact}
Fix $d\ge3$. For each of the following assertions the space, the
support of each marginal, and the cost are fixed as $K$ ranges over
$\mathcal K$. The probability marginals are nonatomic and depend
continuously in total variation and affinely on $K$. For any prescribed
$\epsilon_0>0$ the constructions can be made with only one marginal
varying, all versions of that marginal bounded above by $1+\epsilon_0$
times any other.
\begin{enumerate}
\item In a compact subset of a Euclidean space of dimension depending
only on $d$, with pairwise disjoint marginal supports, the set of
optimal plans is a copy of $K$, the same set for every strictly
increasing continuous diameter price.
Under each optimal plan, conditionally on any one coordinate, the
joint distribution of the other coordinates has two or three atoms
almost everywhere. For $d=3$ this holds for either other coordinate
alone.
\item On one compact metric space, for every $\alpha>\alpha_d$, the
sets of optimal plans and of their diagonal measures for the cost
$D^\alpha$ are both copies of $K$, with each plan determined by its
diagonal. The same instance works for all these exponents. At
$\alpha=\alpha_d$ the same two copies occur as exposed faces, obtained
by minimizing total diagonal mass.
\item Fix $a>\alpha_d$. The assertion for all $\alpha\ge a$ in part 2
can be realized in a fixed finite-dimensional strictly convex normed
space. It holds in Euclidean space if
\[
                (2d/(d-1))^{a/2}>d/(d-1).
\]
\end{enumerate}
The homeomorphisms from $K$ to the indicated copies can be chosen
continuous in total variation, jointly in $(K,x)$ for $x\in K$,
and affine on this incidence set.
\end{theorem}

Thus $\alpha_d$ is also the sharp threshold for unrestricted diagonal
universality on compact metric spaces. At equality the face assertion
coexists with the lower-set obstruction in Theorem~\ref{restore}.
The constructions require a summable infinite system, a way to
preserve its solutions after replacing points by circles, and
geometric realizations of the resulting constraints.

\begin{lemma}[Summable equations]\label{summable}
For every $\epsilon_0>0$ there is one countable system of the form \eqref{rows}, with
the color, degree and clique properties of Lemma~\ref{incidence},
and positive capacities $A_v$ of finite sum, such that the following hold.
\begin{enumerate}
\item The positive right sides $B_j(K)$ are continuous and affine
in $K$ and have a fixed total $T$ in each color. Only color zero
depends on $K$, and the ratios of corresponding entries for any two
parameters are bounded above by $1+\epsilon_0$.
\item Each row has two or three entries. The nonnegative solutions are a copy of $K$. They satisfy
$0<x_v\le A_v/2$, and the correspondence $(K,x)\mapsto (x_v)_v$
is continuous into $\ell^1$ and affine.
\item For each incidence $(v,j)$ one can fix a circle rotation
$\tau_{vj}$ such that all nonnegative measurable solutions of
\[
       \sum_{v\sim j} X_v(\tau_{vj}^{-1}t)=B_j(K)
                  \quad\text{for almost every }t\in\R/\Z
\]
are constant almost everywhere, in normalized Lebesgue measure.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\xi\in Q$ for the original point. Enumerate all nonzero
finitely supported integer vectors $a^j$, set $L_j=\|a^j\|_1$, and
$h_j(K)=\max_{\xi\in K} a^j\cdot\xi$. These are continuous affine
functions of $K$. The relaxed inequalities $a^j\cdot\xi\le h_j(K)+1$ cut out
$K$ even among all real sequences. Indeed, separation in finite
coordinate projections and rational approximation give a strict
integer separation of any outside point. Its positive integer multiples
eventually absorb the extra one. This leaves strictly positive slack at
every feasible point of every relaxed inequality. Choose strictly increasing integers $l_j$ exceeding all
indices in the support of $a^j$, with $L_j^2 2^{-l_j}\le2^{-j}$.

For $n\ge1,k\ge0$ represent $\xi_n$ by the variables
$y_{nk}=2^{-n-k}(1+\xi_n)$. Create their complements by
$y_{nk}+\bar y_{nk}=3\cdot2^{-n-k}$ and impose
$2y_{n,k+1}+\bar y_{nk}=3\cdot2^{-n-k}$, treating double occurrences
separately in the later coloring. Before imposing the tests this allows
$-1\le\xi_n\le2$. For the $j$th test put
$\delta=2^{-l_j}$ and $L=L_j$. Take $|a^j_n|$ copies of $y_{n,l_j-n}$
for a positive coefficient, or of its complement for a negative one.
Call the resulting list $w_1,\ldots,w_L$. Form partial sums by
\[
 z_m+\bar z_m=3m\delta,\qquad
 z_{m-1}+w_m+\bar z_m=3m\delta\qquad(1\le m\le L),
\]
omitting $z_0$. Fix a positive integer $P$ with $1/P\le\epsilon_0$.
Set $C=\sum_n((a_n^j)_++2(-a_n^j)_+)$ and
$\gamma=\delta(C+h_j(K)+1)$. Thus $z_L=\delta(C+a^j\cdot\xi)$
and $L\delta\le\gamma\le3L\delta$.
Introduce a slack $s$ and two variables $u,w$ by
\[
 z_L+s+w=(P+3)L\delta,\quad
 2u=2(PL\delta+\gamma),\quad 2w=2((P+3)L\delta-\gamma).
\]
The last two right sides have fixed sum and ratios across all $K$
at most $1+1/P$, since the range of $h_j$ has length at most $L$.
Existence of the nonnegative slack is precisely the relaxed test.
Consequently all variables are uniquely specified by $(K,\xi)$ and
strictly positive. In particular the initial pairs take values between
one and two times $2^{-n-k}$, and $z_m\le2m\delta$.

Every variable occurs finitely often. There are positive bounds $b_w$
for these uncolored variables with $\sum_p b_{w(p)}<\infty$, summed
over occurrences $p$ of variables $w(p)$. Indeed take $2\cdot2^{-n-k}$
for the initial pairs and $(P+3)L\delta$ for variables created in a test.
The base equations cost a convergent double series and each test
contributes $O_P(L^2\delta)$. The right sides are summable as well.

Apply the construction of Lemma~\ref{incidence}, using $H_w=2b_w$
in the links for each variable $w$. Make one change in the three
primary copies of each pair of double-occurrence rows prescribing $u,w$.
Keep these two rows in color zero. In each other color replace the
pair by two rows, each joining one occurrence of $u$ and one of $w$
with the prescribed sum $(2P+3)L\delta$, using each occurrence once. For $d>3$ duplicate color one throughout instead
of color zero. The link equations still identify all occurrences
of the same uncolored variable, so these operations keep precisely
the desired solutions. The clique proof in Lemma~\ref{incidence}
still applies. Each new primary row joins only variables of one
primary color, whereas two variables linked to the same $Y$ have
different primary colors. The only variable right sides are the
two double-occurrence rows in color zero, with fixed sum and the asserted
ratio bound. Use $A_v=2H_w$ for variables of types $X,Y$. The links
have strictly positive complements since $H_w=2b_w$.
Summability and coordinate continuity imply continuity in $\ell^1$.
In particular $\sum_v x_v=T$ by summing a single color.

Use identity rotations throughout, with one exception at
each occurrence $p$. In the link between $X_{p,1}$ and $Y_{p,+}$
rotate the argument of $X_{p,1}$ by a fixed irrational angle in turns.
The three unshifted links with $Y_{p,-}$ still give the same function
on the three $X$'s. The unshifted link from $X_{p,2}$ to $Y_{p,+}$
then forces that function to agree almost everywhere with its irrational
translate. It is bounded by the links, hence constant almost everywhere
by its Fourier coefficients. The remaining equations give precisely
the scalar system. In duplicating color one beyond three colors,
duplicate the rotations too.
\end{proof}

\subsection{Realizing the whole optimal set in Euclidean space}

The following observation will be useful twice. Suppose two countable
lists of circles, called left and right, have prescribed pairs of
the form $(j,t),(k,\tau t)$ for rotations $\tau$, with at most $m$
choices of $(k,\tau)$ per $j$. There are bounded vectors $P(j,t)$,
$Q(k,s)$ of fixed finite dimension depending only on $m$ such that
\begin{equation}\label{marker}
       \la P(j,t),Q(k,s)\ra\ge0,
\end{equation}
with equality precisely on prescribed pairs. In fact give the right
circles distinct numbers $z_k\in[0,1]$ and write $e(t)=e^{2\pi it}$.
Take the product over the choices $(l,\tau)$ at $j$ of the factors
\[
 (z_k-z_l)^2+|e(s)-e(\tau t)|^2 .
\]
In the expansion in monomials of $z_k,\Re e(s),\Im e(s)$ of degree
at most $2m$, take the coefficients as $P$ and the monomials as $Q$.
Both have uniform bounds. An empty product is one.

\begin{proof}[Proof of Theorem~\ref{compact}, part 1]
Give row $j$ a circle carrying mass $B_j$ uniformly in its color.
For different colors prescribe the pairs
$(j,\tau_{vj}t),(k,\tau_{vk}t)$ whenever $v$ belongs to both rows.
There are at most three choices of partner in a fixed other color.
For each unordered color pair use a separate Euclidean block with
coordinates $\epsilon P$ and $-\epsilon Q$ for its two sides as in
\eqref{marker}, taking zero for all other colors. Add a private block
for each color with small multiples of a distinct row label in $[0,1]$
and the two unit-circle coordinates, ensuring injectivity. Finally
add a private positive coordinate making all squared norms $1/2$.
This works for sufficiently small common $\epsilon$ by boundedness.
The dimension used is at most
$\binom{9}{3}\binom d2+4d$ by counting monomials of degree at
most six in three variables. Take the compact closure. Supports of different colors are at distance
at least one, with equality on the original circles precisely for
prescribed pairs. No plan can charge additional limit points outside
the union of the original circles since the marginals do not.

A tuple of diameter one now consists precisely of the rows of one
variable $v$ at a common parameter $t$ transformed by the rotations.
Indeed all pairwise incidences identify one variable by the clique
property, and the pair maps agree in that variable's parameter. In fact two
rows from distinct original colors share at most one variable.
Compatibility across the three original colors fixes a common
parameter, and each duplicate row is tied to it through either
of the two other original colors.
Placing uniform mass $x_v$ on each such circle of tuples realizes
the marginals at the least possible cost. Conversely any optimum
is concentrated on them. Its masses have densities $X_v(t)$ in the
common parameter because each projected measure is dominated by a
uniform marginal on a row circle. The marginal equations are
those in Lemma~\ref{summable}, so all densities are constant.
At each row the conditional probabilities of its incident variables
are $x_v/B_j>0$. They give distinct partners in each different original color
because two different variables cannot share two rows of different
original colors. For duplicated colors that last assertion need
not hold between a row and its duplicate, but the tuple itself
still has two or three possible values.
Normalizing by $T$ gives probability marginals. All measures are
summable combinations of fixed laws with coefficients continuous
in $\ell^1$ and affine. This proves the assertion, including the
topological claims by compactness.
\end{proof}

\subsection{A fixed metric for the transition}

\begin{proof}[Proof of Theorem~\ref{compact}, part 2]
Use the second construction of Theorem~\ref{universal} with circles
instead of points. Write $v(t), j(t), p_{e,i}(t)$ for the respective
circles. For $e=(v,j)$ of color $c$, make the set
\[
 \{v(t),j(\tau_{vj}t)\}\ \cup\
 \{p_{e,i}(t):i\ne c,h(c)\}
\]
a clique of distance one for every $t$. We detail how to do this
compactly, keeping distance two between different colors away from
the variable sites.

Use one type for all variables. In each color use one type for rows
and one type for each private index. Within each type arrange the
circles over distinct points of $\{1/n:n\ge1\}$, and include the
limit circle over zero. Use the product metric rescaled to have
diameter at most $1/4$ in each type. Between nonvariable types of
different colors set the distance to two. For every other pair of
different types use one plus the distance of the pair to the closure
of its prescribed edges, in the sum product metric, using a constant
$3/2$ if there are none. This defines a metric. For three different
types all distances are in $[1,2]$, and for two points in the same
type the requisite Lipschitz inequality follows from the distance
formula. The closure adds no edges between original circles because
their labels are isolated and the prescribed rotations have closed
graphs. This space is compact. As above only the original circles
carry mass.

Put $A_v$ uniformly on $v$ in all coordinates, and on each $p_{e,i}$
only in coordinate $i$. On $j$ put $S_j=\sum_{v\sim j}A_v$ uniformly
in coordinate $h(c)$ and $S_j-B_j$ in coordinate $c$.
All these masses are positive.
Only coordinate zero varies. Since $B_j\le S_j/2$, the ratio bound
for $B_j$ passes to $S_j-B_j$ as well. For each scalar solution, take the
two tuples in \eqref{atom} at the prescribed parameters, with respective
uniform masses $x_v$ when using $v$ and $A_v-x_v$ when using $j$.
Add the diagonal of mass $A_v-x_v$ on $v$. The marginal identities
follow as in the finite construction. The common total mass is
$(d+1)\sum_v A_v-T$, independent of $K$.

For the price $(d-1)D^\alpha$ use the same potentials as in
Theorem~\ref{universal}, constant on types. Within one type their
sum is zero. With at least two types but at most one nonvariable
color the sum is at most $d-1$, and equality with the price requires
a clique of distance one. On such a contact with positive diameter
each prescribed private type is needed, and $h(c)$ uses the row.
The private entries force the incidence and parameter.
The remaining entry $c$ must use the variable or row of that incidence.
Thus these contacts are precisely the two tuples already used.
Across colors the diameter is two and the sum is at most $d$.
Hence for $\alpha\ge\alpha_d$ the proposed plans are optimal.

For $\alpha>\alpha_d$ the cross-color inequality is strict.
For $\alpha=\alpha_d$ any additional proper contact must use
value one in every coordinate, in particular no variable and no row
in its own color coordinate. Let $x_v$ now denote the total deficit
on $v$ of any optimal plan. In each of the $d$ colors the corresponding
incidence at $v$ uses the variable with mass $x_v$. Write $y_e$ for
the mass of its other tuple. Any private index gives
$x_v+y_e\le A_v$. Since the row's color coordinate can only come from
these other tuples,
\[
   \sum_{e=(v,j)} y_e=S_j-B_j,\qquad
   \sum_{v\sim j}x_v\le B_j .
\]
Consequently $\sum_v x_v\le T$, with equality precisely when all
private masses are exhausted by the two incidence tuples. When all incidences have $x_v+y_e=A_v$, all row masses in coordinates
$h(c)$ are exhausted too. Thus no cross-color mass remains. Conversely,
without cross-color mass all these equalities hold.

It follows that minimizing total diagonal mass exposes precisely
the plans without cross-color mass. On this optimal set the functional
is continuous linear, given by integration of $(1-D)_+$.
For the diagonal measures themselves it is simply total mass.
In a plan without cross-color mass the deficit on $v$ has density
$X_v(t)$, common to its incidences. The private marginals prescribe
the density $A_v-X_v(t)$ of the other tuple. The row equations are then
those of Lemma~\ref{summable}, so all densities are constant. This
proves bijectivity for both copies. The same summability argument as
in part 1 proves continuity and affinity after the fixed normalization.
\end{proof}

\subsection{Normed and Euclidean realizations of the diagonal}

\begin{proof}[Proof of Theorem~\ref{compact}, part 3]
Choose a normed space containing $d$ unit vectors $b_c$ with
$\|b_c-b_{c'}\|>R=(d/(d-1))^{1/a}$ for $c\ne c'$.
For a strictly convex example take coordinate vectors in $\ell_p^d$
with $p>1$ sufficiently close to one. For the Euclidean assertion
take a regular simplex of circumradius one. Add an orthogonal Euclidean
space, taking the square root of the sum of squared norms. This preserves
strict convexity.

This time the variables $v$ and rows $j$ form a central family of circles.
For each incidence $e=(v,j)$ with color $c$ use just one outer circle
$b_e(t)$ near $b_c$. Prescribe its two partners as $v(t)$ and
$j(\tau_{vj}t)$. We can arrange the following distances for distinct
positive numbers $r_e$ all close to one.
\begin{enumerate}
\item Every central point has distance at least $r_e$ from $b_e(t)$,
with equality precisely at the two partners among original circles.
\item Distances between outer circles of different colors exceed
$R\sup_e r_e$.
\end{enumerate}
Indeed apply \eqref{marker} with $m=2$, using the outer family on
the left. Place $\epsilon P$ on the left and $-\epsilon Q$ on the
right in an auxiliary Euclidean block. Add small private labels and
circle coordinates for injectivity as before, with left and right
blocks orthogonal. Pad the auxiliary vectors on each side to a fixed
small norm $\eta$ using separate coordinates. Central points have
base component zero. Give outer points base component $l_e b_c$
with distinct $l_e$ close to one. The squared distances across the
two families are
\[
       l_e^2+2\eta^2+2\epsilon^2\la P,Q\ra .
\]
Take $r_e=(l_e^2+2\eta^2)^{1/2}$. The strict separation of the
$b_c$ gives the second assertion by choosing $\eta$ and the variations
of $l_e$ sufficiently small. Again use the compact closure.

Give variable circles mass $A_v$ in every coordinate. On the outer
circle $e$ put $A_v$ in every coordinate except $c$, where it has
zero. The row circle $j$ has $S_j-B_j$ in coordinate $c$ alone.
All these measures are uniform along their circles. Use the tuple
repeating $b_e(t)$ at every coordinate except $c$. At $c$ use
$v(t)$ with mass $x_v$ or $j(\tau_{vj}t)$ with mass $A_v-x_v$,
and put $A_v-x_v$ on the variable diagonal. Again these plans have
the given marginals and the same constant total as before.

On the marginal supports assign potential $r_e^\alpha/(d-1)$ on
outer circles and zero on central circles. For tuples visiting two
outer colors the inequality is strict by the second distance bound
and $\alpha\ge a$. For a single outer color at least the color coordinate
must be central. Its distances bound the price below by the largest
$r_e^\alpha$ visited. Equality forces $d-1$ outer entries, all on
the same circle by distinctness of the $r_e$, and all at the same
parameter by uniqueness of the partner parameter on that circle.
For purely central tuples only diagonals have equality. These
inequalities on the full-measure product of marginal supports suffice
by integration. The proposed plans attain equality, so every optimizer
uses just the indicated tuples. The deficit and rotated row equations
now give the same conclusion as before. All three parts of
Theorem~\ref{compact} follow.
\end{proof}

\section{Universality near a unique optimum}

\begin{cor}[One smooth change of density]\label{smooth}
In both finite-dimensional realizations of Theorem~\ref{compact}
there is a single fixed instance with a unique optimum such that
every compact metrizable convex set is realized arbitrarily close to
that instance. Only one probability marginal changes, by multiplication
by a positive smooth function on the ambient vector space as close to
one as desired in the uniform norms of any finite number of derivatives,
including order zero. The corresponding optimal sets approach the
unique plan in total variation. In part 3 this holds simultaneously
for the optimal diagonal measures. In particular it holds in Euclidean
space for the diameter itself at every arity $d\ge3$.
\end{cor}

\begin{proof}
In Lemma~\ref{summable} take $P=P_j$ in test $j$, with
$P_j\ge 2^{j^2}+1/\epsilon_0$. In choosing $l_j$ impose
$(P_j+3)L_j^2 2^{-l_j}\le2^{-j}$. This retains summability and
replaces the relative discrepancy bound at the two varying rows
of test $j$ by $1/P_j$.

The private label coordinates in the Euclidean blocks of parts 1
and 3 can be chosen so that one linear coordinate, after rescaling,
equals $1/(2j)$ and $1/(2j+1)$ respectively on the two varying row
circles of test $j$. Use distinct negative labels on all other circles
in the same block, and zero outside the block. These private labels
are independent of the numerical labels in \eqref{marker}.
Consequently the indexed positive labels $1/m$ have disjoint
neighborhoods of radii $1/(8m^2)$ missing all other labels.

Take the base instance $K_0=\{0\}\subset Q$. Its plan is unique.
For any $K$ put $K_n=\{(0,\ldots,0,\xi_1,\xi_2,\ldots):\xi\in K\}$
with $n$ leading zeros. These sets are copies of $K$, and converge
to $K_0$ in Hausdorff distance, uniformly over $K$. For each fixed
test the two varying masses eventually equal their base values, since
the test has finite support. The density ratio on the varying marginal
is constant on each circle. Extend it to the ambient space by adding
to one a sum of bumps in the label coordinate, each equal at its center
to the discrepancy from one there. Use a fixed smooth bump between
zero and one, one at zero, supported in $(-1,1)$, rescaled to the
indicated neighborhoods. Its contribution at order $r$ is bounded by
$C_r m^{2r}/P_{\lfloor m/2\rfloor}$. Thus the sum is smooth, including
at zero, and every derivative of the difference from one tends uniformly
to zero as $n$ grows. Positivity follows from disjointness and the
positive ratios.

Finally joint continuity in Theorem~\ref{compact} gives the total
variation assertion, since every $\xi\in K_n$ tends uniformly to zero.
For the diameter price take $a=1$ and use $2>d/(d-1)$ for $d>2$.
\end{proof}

The measures themselves are countable mixtures of uniform circle
parameters, singular with respect to ambient volume. Smoothness is an
assertion about the change of density relative to the fixed measure.

\section{Analytic variation of one marginal}

We can prescribe the dependence on a parameter as well as the
individual sets of optimizers. The entire graph is the appropriate
object, since the fibres can jump even along analytic curves.
A family of smooth functions below is called entire in the parameter
if it extends holomorphically to all complex parameter values in each
uniform norm of finitely many spatial derivatives. Only real parameters
in the indicated cube are used as probability data.

\begin{theorem}[Prescribing the graph of optimal plans]\label{whole}
Let $d\ge3$ and $B=[0,1]^m$. There are fixed pairwise disjoint compact
Euclidean supports and fixed nonatomic probability marginals on
them with a unique optimal coupling. Let $\mathcal G\subset B\times Q$
be any closed set with nonempty convex fibres. A positive smooth
multiplier of one marginal, entire in $b\in B$, can be chosen so that
the graph
\[
 \{(b,\pi):\pi\text{ is optimal at } b\}
\]
is homeomorphic over $B$ to $\mathcal G$, by maps affine on each fibre.
This holds in total variation, simultaneously for all strictly increasing
continuous functions of the diameter. The multiplier can be arbitrarily
close to one, uniformly with any prescribed finite number of derivatives
in space and parameter. All plans can simultaneously be kept arbitrarily
close in total variation to the original plan. Every plan still has two
or three conditional choices almost everywhere from each coordinate.

In a second fixed Euclidean realization, for the diameter price,
both the plans and their diagonal measures have the prescribed graph.
\end{theorem}
\begin{proof}
The necessity of a closed graph for the weak topology follows here
directly from continuity of the data in total variation. Couple each
old coordinate to its new marginal keeping all but its variation
distance fixed, and apply these conditional transitions to a plan.
Boundedness of the cost gives continuity of the minimum. Convexity
of the fibres follows by linearity.

We adapt Lemma~\ref{summable}. Enumerate once and for all pairs
$(a^j,p_j)$ of a nonzero finitely supported integer direction and
a rational polynomial on $B$ satisfying
\[
 m_j=\min_Q a^j\cdot\xi\ \le p_j(b)\le\
 M_j+\tfrac12,\qquad M_j=\max_Q a^j\cdot\xi.
\]
Use $h_j(b)=p_j(b)$ if it majorizes $\max_{\xi\in\mathcal G_b}a^j\cdot\xi$
throughout $B$, and $h_j(b)=M_j$ otherwise. The choice is made for
the entire polynomial. Then
\[
 \mathcal G_b=
 \{\xi\in\R^{\N}: a^j\cdot\xi\le h_j(b)+1\text{ for all }j\}.
\]
Indeed the support function in a fixed direction is upper
semicontinuous by compactness. At any one point it has polynomial
majorants from this list as close to its value as desired. For a
support function $u$ take the continuous majorants
$\sup_{x\in B}(u(x)-k\|x-b\|)$, which decrease pointwise to $u$.
Approximate uniformly by rational polynomials and add a small rational
constant to keep the inequality and the half-unit upper allowance.
A strictly separating integer direction, multiplied by a sufficiently
large positive integer, therefore excludes any prescribed outside
point. All relaxed inequalities have strictly positive slack on
the graph.

Use the same rows and rotations with these $h_j$, allowing also
the reference choice $h_j=0$ throughout, which gives just $\xi=0$.
Now $L_j\delta\le\gamma\le (2L_j+3/2)\delta$, since
$C+m_j=L_j$ and $C+M_j=2L_j$. Take $P_j$ large in the two
double-occurrence rows and replace $P+3$ by $P_j+4$ in the test,
and $2P+3$ by $2P_j+4$ in its paired sums. Bounds
$(P_j+4)L_j\delta$ work for the new test variables, independently
of the graph. All rows have the same incidences and the two changing
rows have constant sum. In particular the normalizations are fixed.
Choose
\[
 P_j\ge 2^{j^2}\left(2+\max_{|z_i|\le j}|p_j(z)|/L_j\right),
 \qquad (P_j+4)L_j^2 2^{-l_j}\le 2^{-j}
\]
with $l_j$ increasing as before. Parts 1 and 3 of
Theorem~\ref{compact} apply with their fixed labels, links and
geometric blocks. In each case a varying row mass divided by its
reference mass differs from one by at most $2^{-j^2}$ on the
complex polydisc of radius $j$. In part 3 the site mass is $S_j-B_j$ with $S_j$ fixed and $S_j\ge 2B_j$ at the reference, so the same bound holds.
The bumps of Corollary~\ref{smooth} consequently converge in every
spatial derivative norm locally uniformly on complex parameter
space. They give the required entire multiplier. On $B$ it is
positive and has integral one against the reference law.

For smallness, replace all the fibres by their copies with $n$
leading zero coordinates. In every test supported in those coordinates
choose $h_j=0$ instead. These choices still describe the shifted
graph. They enforce all the leading zeros by integer multiples,
and for every direction supported on the tail the full list of
tests remains. Thus each fixed row eventually agrees identically
with the reference. The tail estimates and Cauchy's formula give
the required uniform approximation with derivatives.
The correspondence to plans is continuous on the graph and affine
on fibres by the row formulas and summability. It is injective
on each fibre by recovery of the initial variables. The same reasoning
applies to the diagonal in part 3. Compactness proves the homeomorphisms.
The plan masses converge to the reference masses uniformly by the
summable bounds, since each fixed initial variable and each fixed
test eventually have their reference values.
\end{proof}

\begin{cor}[One curve and the uniqueness sets]\label{onecurve}
There is a single entire variation of one marginal on $[0,1]$
with a unique optimum at zero such that in \emph{every} interval
$(0,\eta)$ the optimal sets include affine homeomorphic copies
of all nonempty compact metrizable convex sets. On a parameter
cube the possible sets of uniqueness for the variations in
Theorem~\ref{whole} are precisely the $G_\delta$ sets.
\end{cor}
\begin{proof}
The Hausdorff space $\mathcal K$ is compact metrizable, since
convexity is closed in the compact hyperspace of $Q$. A Cantor set
maps continuously onto it. This classical fact follows by successively
covering each compact piece by finitely many compact subsets of
diameters tending to zero, using finite blocks of binary digits to
choose the successive pieces. Put disjoint Cantor sets in
$(2^{-n-1},2^{-n})$, $n\ge1$. On the $n$th use such a surjection
followed by the insertion of $n$ leading zeros. Use $\{0\}$ at
zero and one, and interpolate over the complementary intervals
by Minkowski convex combinations. With the weighted $\ell^1$
metric on $Q$ this family is continuous in Hausdorff distance,
including at zero, by the vanishing diameters of the shifted cubes.
Apply Theorem~\ref{whole} to its graph.

For a compact graph in metric spaces the parameters at which the
fibre has diameter at least $1/k$ form a compact set. This proves
necessity. Given a countable union $\bigcup_{j\ge1} F_j$ of closed
sets, use the closed graph of the segments
$[0,\sum_{j\ge1}2^{-j}\ind_{F_j}(b)]$ in the first coordinate of $Q$.
The endpoint is upper semicontinuous by uniform convergence.
Theorem~\ref{whole} realizes the given union as the nonuniqueness set.
\end{proof}

\section{Simplex costs and barycentres}

Let $T(x)$ denote the unique minimizing point defining $C(x)$.
The barycentres in \eqref{barycentre} are precisely $T_\#\pi$
for the minimizing joint plans for $C$. Indeed, projection onto the
closed convex hull of the compact supports decreases every objective
outside that hull. Strict convexity gives uniqueness of the point
$T(x)$ and compactness gives continuity. For any joint plan one may
transport all its coordinates to $T(x)$. Conversely, take minimizing
transports to a proposed barycentre and couple their sources independently
conditional on the target. The integral of $C$ against their joint
law is at most the proposed value. At equality the target agrees
almost surely with $T(x)$. The same two comparisons, starting from
a minimizing joint plan which exists by compactness, prove existence
and the stated identification.

\begin{lemma}[Changing one edge]\label{simplex}
On nondegenerate Euclidean simplices the function $C$ is strictly
increasing in each squared edge length with the other squared lengths
fixed. For the regular simplex of side one with only edge $01$
changed to squared length $u$, write $F(u)$ for its cost.
There is $\eta_*>0$ depending only on $P$ such that
\[
   G(s,t)=F(1)-F(1-\eta st)
\]
is strictly increasing in either variable when the other is positive
and has positive mixed derivative on $[0,1]^2$,
for every $0<\eta\le\eta_*$, all positive weights and $1<p_i\le P$.
The assertion holds also for $F(u)=u^{\alpha/2}$ with $0<\alpha\le P$.
\end{lemma}
\begin{proof}
The point $T$ cannot equal a vertex. There the gradients due to the
other vertices are nonzero positive multiples of independent vectors.
Write $\rho_i=|T-x_i|^2$ and
\[
 a_i=\tfrac12 p_i\lambda_i\rho_i^{p_i/2-1},\qquad
 A=\sum_i a_i,\qquad \theta_i=a_i/A .
\]
The gradient identity gives $T=\sum_i\theta_i x_i$. The Hessian in
the point variable is positive definite since all distances are
positive. Thus the minimizing point is smooth in a local smooth choice
of simplex coordinates, obtained for instance by Cholesky factorization.
With barycentric coefficients held fixed, the squared distances are
\[
 \rho_i=\sum_j\theta_j d_{ij}
       -\sum_{j<k}\theta_j\theta_k d_{jk},
 \qquad d_{jk}=|x_j-x_k|^2.
\]
The minimum has the same first derivative as this fixed-coefficient
competitor, hence $\partial C/\partial d_{jk}=A\theta_j\theta_k>0$.
The domain of nondegenerate squared distance arrays is convex,
since the Gram matrix based at one vertex is linear in the array and
must be positive definite. Thus the comparison also holds for
simultaneous increases.

For $1/2\le u\le1$ the modified simplex exists, for example by
retaining the other vertices and shortening the displacement of the
two distinguished vertices from their midpoint in a regular simplex,
then translating that midpoint orthogonally to all differences in
the original simplex to restore the other distances. With $\theta$
held fixed, the derivative $r_i$ of $\rho_i$ is
$\theta_1(1-\theta_0)$ for $i=0$, $\theta_0(1-\theta_1)$ for $i=1$,
and $-\theta_0\theta_1$ otherwise. In particular
\[
 |r_i|\le(1-\theta_i)^2,\qquad
 \sum_i\theta_i|r_i|\le3\theta_0\theta_1,\qquad
 \rho_i\ge \tfrac14(1-\theta_i)^2 .
\]
For the last inequality divide by $(1-\theta_i)^2$ and use the
squared distance to a convex combination of the remaining vertices.
For $i=0,1$ the only possible reduction from the regular value
$(1+\sum_j q_j^2)/2$ is at most $q_{1-i}/2$ for the corresponding
convex weights $q$. For other vertices there is no reduction.
The second derivative of the minimum is bounded above by that of the
fixed competitor. Thus
\[
 F''\le \sum_i (p_i/2-1)a_i r_i^2/\rho_i
       \le 6(P-2)_+ F'.
\]
Since $G_{st}=\eta(F'-\eta st F'')$, taking
$\eta_*=1/(16(1+P))$ suffices. The power assertion follows by
differentiation.
\end{proof}

In the Euclidean embeddings below give each input a private coordinate
block containing a positive constant, together with injective
coordinates for its points. All other inputs vanish on that block.
The vertices of every tuple are then affinely independent. From
$T(x)$ recover each $\theta_i$ using the private constant, hence each
$x_i$. This gives a continuous inverse on the image by compactness.
Consequently $T_\#$ identifies joint minimizers and barycentres by
an affine homeomorphism. It also preserves total variation distances.

\begin{cor}[All exponents for the analytic family]\label{allp}
The disjoint Euclidean constructions of
Theorems~\ref{compact} and~\ref{whole} realize the same prescribed
graphs by the sets of barycentres, simultaneously for all $p_i>1$
and all positive weights. The same is true for
Corollary~\ref{onecurve}. In these realizations no upper bound on
the exponents is required.
\end{cor}
\begin{proof}
Insert the small private constants before padding the norms.
The distinguished tuples have all edges one, and every other
tuple on the original circles has at least one larger edge and
none smaller. Lemma~\ref{simplex} proves the claim. For the statement
about one curve use the same parameter graph.
\end{proof}

\section{Affine right sides and ordered pairs of arcs}

We prove Theorem~\ref{straight}. We use auxiliary coordinates in
$(0,1)$ with Lebesgue measure $dt$ on every row, identifying the two
ends when evaluating translations modulo one. All equations on these
coordinates hold almost everywhere. A row with prescribed density
$B(t)$ requires the sum of the measures of its incident alternatives
to be $B(t)\,dt$. Except where explicitly allowed, each alternative
has a single angular parameter, and in each incident row its coordinate
is this parameter plus a specified translation. Its mass has a density
because its projection is bounded by a row density.

\subsection{Linear equations in functions}
The construction of Lemma~\ref{incidence} works without change for
countably many rows with finite occurrences of every variable.
Apply it to sum equations for nonnegative bounded functions. Allow
each occurrence to be read after a fixed translation. Concretely all
three primary copies use that translation at the occurrence and the
links read the unshifted functions. Set the link constant separately
for each variable, strictly above its prescribed bound. Then the
unrotated links identify the occurrence functions pointwise and
determine their complements uniquely. For a variable required to
be constant, apply also the irrational rotation in the proof of
Lemma~\ref{summable}. This forces constancy without changing any
other variable. All these operations work with repeated summands.

We will use only sums, halves, complements, equalities and inequalities
with specified positive bounds. For clarity, a bounded sum $x+y=z$
uses $z+\bar z=C$ and $x+y+\bar z=C$ for a sufficiently large $C$.
The same device with repeated occurrences gives halves.
An inequality $x\le y+c$, $c\ge0$, uses
$y+\bar y=C$ and $x+\bar y+s=C+c$ with a unique nonnegative slack
$s$. Long sums are formed by partial sums. Thus all uncolored
equations have at most three terms and positive right sides.

\begin{lemma}[Reading the integral of a step function]\label{average}
Suppose $0\le U\le H$ is $H$ times the indicator of a circular
interval, possibly empty. There are fixed sum equations as above
relating $U$ to a constant $u$. They admit a solution precisely
when $u=\int U\,dt$, and all auxiliary functions are unique. The
sum of the row masses, including the links, is $O(H)$.
\end{lemma}
\begin{proof}
Use $G_0=U$, $v_0=u$, and prescribe
\[
 4G_{k+1}(t)=G_k(t)+G_k(t+2^{-k-1}),\qquad
 2v_{k+1}=v_k,\qquad
 |G_k(t)-v_k|\le H4^{-k}\quad(k\ge0).
\]
Require $0\le u\le H$ using a complement. Then $2^kG_k$ is the
average of $U$ over the $2^k$ equally spaced translates. Their count
in a circular interval differs from $2^k$ times its length by at
most one. The displayed tests therefore hold for the integral and
force it by passage to the limit. Each level uses a bounded number
of terms of size $O(H2^{-k})$ and can use right sides and link
constants of that order. The doubled and quadrupled terms use
successive addition. Every variable occurs finitely often.
All operations and slacks are determined by $U,u$.
\end{proof}

\subsection{Two distinguished triples of rows}
For now take three colors. Fix a smooth nonnegative function $\phi$
of integral one supported inside $(1/3,2/3)$, symmetric about $1/2$.
Use two triples of primary rows of colors $0,1,2$. Their densities are
\[
    (H+\sigma\phi,H,H),\qquad (H-\sigma\phi,H,H)
\]
with $|\sigma|(1+\|\phi\|_\infty)\le H/10$.
In the first triple one special alternative $M$ meets all three rows.
Besides it the three rows have respectively one occurrence of $U,V,V$.
In the second triple use a new special alternative $M'$ with
other occurrences $V,U,U$. Here these six occurrences are precisely
the three colored copies at one occurrence each of $U,V$.
They go into the usual links, with zero primary translations. The
special alternatives have no links. All other occurrences of $U,V$
in the system are ordinary. The link constants for $U,V$ may be $2H$.

The triangle property persists. A special alternative meets only
its three private rows. The three other variables in these rows
are distinct $X$'s, with no shared equation between any two of them,
since their primary equations have already been used. Thus there
is no new triangle formed by three pairwise meetings in distinct
rows. Pairwise uniqueness of a shared row also persists.

In a special alternative allow different parameters $t$ and $s$
in colors zero and one. In color two use the same parameter as
in color one. We will force a particular measure on $(t,s)$.
Take a smooth function $\psi$ on $[0,1]$, positive inside, flat
and zero at the ends, symmetric about $1/2$, strictly increasing
on $(0,1/2)$ and bounded by one. The rule is to match as much of
the two row measures as possible in decreasing order of $\psi$,
pairing the same sides of the midpoint. This gives a unique partial
coupling. Indeed each side contains half the mass at every range
of heights, and each height on a given side determines the point.

In the first triple, if $\sigma\ge0$, the unmatched density in color
zero is $H$ on the two end intervals of total length $\sigma/H$,
and zero elsewhere. None is unmatched in colors one and two.
If $\sigma<0$ the unmatched density is instead $H$ on the two ends
of total length $|\sigma|/H$ in each of colors one and two.
These formulas use the support of $\phi$ and the smallness of
$|\sigma|/H$. The second triple gives the same $U,V$ with the
roles interchanged. In both cases the unmatched densities agree
with the links, and
\begin{equation}\label{hinge}
                   \int U+\int V=|\sigma|.
\end{equation}
The two end intervals form a single circular interval.
The ordered pair measures vary weakly continuously with $\sigma$:
on either half use the inverses of the strictly increasing cumulative
masses measured from the midpoint, up to the smaller total on
that half. The unmatched densities vary continuously in $L^1$.

\subsection{Coding a closed graph}
Use the notation $a^j,L_j,C,m_j,M_j$ of the support tests above,
with $C$ depending on $j$. Enumerate all choices of
a nonzero finitely supported integer direction $a^j$, a rational
point $r^j$ of $B$, and a positive integer $N_j$, together with
a rational constant $c_j\in[m_j,M_j+1/2]$. For this enumeration
use the upper tests
\[
       h_j(b)=c_j+N_j\sum_{i=1}^m|b_i-r_i^j|
\]
when they majorize the support function of $\mathcal G_b$ everywhere,
and $h_j=M_j$ otherwise. As in Theorem~\ref{whole},
\begin{equation}\label{newtests}
  \mathcal G_b=\{\xi\in\R^\N: a^j\cdot\xi\le1+h_j(b)\text{ for all }j\}.
\end{equation}
To check this assertion at $b_0$, let $v$ be the upper
semicontinuous support function for one direction. Choose a rational
$c$ just above $v(b_0)$ so that $v<c$ throughout some relative
neighborhood. A large integer $N$ makes the cone of slope $N$
majorize $v$ outside this neighborhood for all centres sufficiently
close to $b_0$. A rational centre can then make the excess at $b_0$
as small as desired. Separation and integer multiples finish the
proof.

Write
\[
         h_j(b)=m_j+\sum_{i=0}^m |\ell_{ji}(b)|.
\]
For an active test the affine functions are $c_j-m_j$ and
$N_j(b_i-r_i^j)$. For a constant test use $M_j-m_j$ and zeros.
There is also a reference choice $h_j=0$ given by $-m_j$ and zeros
for every $j$. It describes the singleton $\xi=0$.

For each test take $H_j=2^{-j}$. Choose
$\delta_j=2^{-l_j}$ as in Lemma~\ref{summable}, reducing it
further so that $L_j^2\delta_j\le H_j$ and, for every choice above,
\[
 \delta_j(1+\|\ell_{ji}\|_{C^1(B)})(1+\|\phi\|_\infty)
              \le 2^{-j^2-10}.
\]
Use the two special triples for each $\sigma_{ji}=\delta_j\ell_{ji}(b)$,
with $H=H_j$. All other rows are fixed. Read the two integrals
in \eqref{hinge} by Lemma~\ref{average}. Use the scalar variables
$y_{nk}$ and the partial sum $z_{L_j}=\delta_j(C+a^j\cdot\xi)$
from Lemma~\ref{summable}. Replace its final test by
\[
       z_{L_j}\le\delta_j(C+m_j+1)+
                    \sum_{i=0}^m\left(\int U_{ji}+\int V_{ji}\right).
\]
These are sum equations by the preceding instructions. The bounds
for the initial variables use a summable double series, the partial
sums cost $O(L_j^2\delta_j)$ per test and the remaining terms cost
$O_m(H_j)$. The right sides of all rows, including the links,
are therefore summable. All positive mass totals in the colors are
equal, since one can take any $\xi\in\mathcal G_b$ and realize
the indicated alternative measures. The total is constant in $b$
and independent of the graph, since the two variations in each pair
of triples cancel. Divide by this fixed total to obtain probabilities.

We have proved the following algebraic assertion. If the indicated
ordered matching is forced for each special alternative, the solutions
correspond bijectively to $\xi\in\mathcal G_b$. For fixed $b$ this
correspondence is affine. Indeed all the nonscalar functions introduced
by averaging are fixed by $b$, and every scalar value is affine in
$\xi$ at that $b$. Joint continuity in the weak topology follows from
the continuity of the ordered matching, $L^1$ continuity of every
finite stage of the averaging equations, and the summable uniform mass
bounds.

\section{The Euclidean realization on connected supports}

\subsection{Distances on the row arcs}
In each color parametrize a circle by $[0,1]$ with its endpoints
identified. Give each row an open arc in sequence, of length
its unperturbed row mass divided by the common total, using
$H_j$ as the unperturbed mass of each special row. There are countably
many arcs, with just their endpoints and a single accumulation point
left over. Use the affine local parameter $0<t<1$ in an arc.
The probability densities in this parametrization are one, except
on the varying arcs, where they are $1\pm \sigma_{ji}\phi(t)/H_j$.
They are strictly positive and smooth, including at the accumulation
point. Indeed derivatives of order $r$ of the differences from one
are bounded by $C_r2^{(r+1)j-j^2}$ there, since the varying arcs have
length proportional to $2^{-j}$. The same holds for the first parameter
derivatives, with a constant depending on $m$. All these functions are affine in $b$.

Here and below, to obtain $d>3$ colors use identical additional
copies of color two. Corresponding copies will have the same
parameter in the resulting plans. Each pair of rows of different
original colors shares at most one alternative and has its prescribed
relative translation if that alternative is ordinary. Between copies
of color two allow corresponding rows alone. Use equal parameters
for those rows, enforced either directly or through colors zero and one.
A transversal clique of row labels determines one alternative by the
first three colors, and the other labels are then forced.

We prescribe squared distances between distinct colors, using the
following two choices.
\begin{enumerate}
\item For barycentres every ordinary allowed pair has squared
distance at least one, equal to one just at its prescribed relative
translation. In a special triple permit arbitrary parameters between
zero and two, at squared distance one. Between one and two require
equal parameters for equality at one. On the special pair of colors
zero and one use squared distance
\begin{equation}\label{score}
       1-\eta\psi(t)\psi(s)
         +\eta\,\chi(t)\chi(s)\ind_{\{(t-1/2)(s-1/2)<0\}},
\end{equation}
with a possibly different $0<\eta\le\eta_*$ for each triple.
Here $0\le\chi\le\psi$ is smooth and strictly positive except at
$0,1/2,1$, flat there, and $\chi/\psi$ is smooth up to the ends.
For example take $\psi(t)=\exp(4-1/(t(1-t)))$ in the interior
and $\chi(t)=\psi(t)\exp(-1/(t-1/2)^2)$.
All pairs of nonincident labels have squared distance strictly larger
than one in the arc interiors.
\item For diameter costs use the same ordinary and nonincident
conditions. Within a special triple give the pairs from color zero
to one and two the same formula \eqref{score}, with common $\eta$
including all copies. Between two colors other than zero in that
triple use
\[
                     1-\eta\sqrt{\psi(s)\psi(s')}.
\]
This last formula overrides the ordinary rule on corresponding
special rows in different copies of color two.
\end{enumerate}

We give a finite dimensional construction to justify the simultaneous
prescriptions, including smoothness. A function of two arc points
which is a finite sum of products of smooth functions on their two
circles is a Euclidean pairing. A separate block for each pair of
colors thus permits a contribution of either sign to the squared
distance, after padding private coordinates to constant norm.
More explicitly a desired squared distance $1+\sum_k P_k Q_k$
uses coordinates $P_k$ and $-Q_k/2$ and norm $1/\sqrt2$ on both
sides. Other colors vanish on this block.

Fix a pair of colors, viewed as left and right. Give the right
arcs distinct isolated labels $z_k=1/k$, $k\ge1$. For each left
arc $l$ there are at most three allowed right labels. As in
\eqref{marker} use the polynomial
\[
 R_l(t,z,s)=\prod_{k\text{ allowed at }l}
     \left((z-z_k)^2+\Phi_{lk}(t,s)\right),
\]
where $\Phi_{lk}=|e(s)-e(\tau t)|^2$ for a prescribed translation,
and zero for pairs with free parameters, including the pairs on which
a reduction below one is required. This has bounded degree in $z$ and
the two circle coordinates of $s$. At any forbidden label $z_k$
it is bounded below uniformly in $t,s$ by a positive number depending
on $l$, by isolation of the finitely many allowed labels.

When a reduction is required there is at most one designated
right label per left arc. Let $L_l(z)$ be a polynomial of degree
at most two, equal to one there and zero on the other allowed
labels, by interpolation. Subtract from $R_l$ a small positive
multiple of $L_l^2$ on that arc. For \eqref{score} multiply this
subtraction by
\[
 1-\frac{\chi(t)}{\psi(t)}\frac{\chi(s)}{\psi(s)}
                  \ind_{\{(t-1/2)(s-1/2)<0\}} .
\]
This factor is a sum of three separated products with smooth
factors on the closed parameter intervals, by flatness at $1/2$.
The small multiplier can depend on $l$, can be decreased at will,
and keeps the polynomial positive at every forbidden label.
Choose it also small enough that all coefficients of its multiple
of $L_l^2$ are bounded by one.

Multiply the resulting expression on each pair of arcs by
$u_l v_k \psi(t)\psi(s)$, using $\sqrt\psi$ in place of $\psi$
in both factors for the block with square-root reductions.
All $u_l,v_k$ are strictly positive constants. Expanding in
monomials as in \eqref{marker} gives a bounded number of separated
products, independent of the number of rows. The factors can be made
smooth on their whole circles by taking $u_l,v_k$ sufficiently small.
Indeed flatness at the ends permits extension by zero there. On
the $l$th left arc choose the scale to bound derivatives through
order $l$ in the global parameter by $2^{-l}$, and similarly on
the right. The bounds can be chosen before the subtractions, by
the uniform coefficient bounds just imposed. Derivatives then
extend continuously by zero to the accumulation point, at every
order. For each special triple take $\eta$ sufficiently small and
positive that all the prescribed reductions use admissible multipliers,
dividing $\eta$ by the finitely many products $u_lv_k$ concerned.
Different triples have disjoint designated rows.

For a dimension count, expand $R_l$ in $z^a e^{2\pi i b s}$,
$a+2|b|\le6$. The three factors give this bound since the squared
chord has only frequencies $0,\pm1$. Real and imaginary parts
require at most $7+2(5+3+1)=25$ real right factors, including
the pure polynomial subtraction. The two side restrictions add
at most ten more, since $\deg L_l^2\le4$. The common right
cutoff and scale are absorbed into the factors.

\subsection{Uniform arclength}
Let $V(t)$ denote all the pair coordinates of one color, in
the global circle parameter. They can be taken arbitrarily small
in any prescribed finite number of derivative norms, by the scale
choices above. Fix any one strictly positive smooth probability
density $w(t)$ in this parameter. Use three private coordinates
\[
   \left(c,a(t)\cos(2\pi u(t)),a(t)\sin(2\pi u(t))\right),
   \qquad a(t)=\sqrt{1/2-c^2-|V(t)|^2},
\]
with $c>0$ small. To obtain speed $Lw(t)$ set $u(0)=0$ and
\[
       u'(t)=
       \frac{\sqrt{L^2 w(t)^2-|V'(t)|^2-a'(t)^2}}{2\pi a(t)}.
\]
For $L$ close to $2\pi/\sqrt2$ the radicand is strictly positive
once $c$ and $\|V\|_{C^1}$ are sufficiently small. At $c=0,V=0$,
the integral of the right side equals $L\sqrt2/(2\pi)$. Hence
by continuity and strict increase there is a choice of $L$ close
to $2\pi/\sqrt2$ with $u(1)=1$. This gives smooth disjoint embeddings,
retains all intercolor distances and permits recovery of the
parameters from the private coordinates. In normalized arclength
$\int_0^t w$, the curves converge in $C^r$ to the private great
circles as $c$ and $\|V\|_{C^{r+1}}$ tend to zero, by the formula
for $u'$. The law $w(t)\,dt$ is uniform in arclength. Take $w$
to be the reference density in each color. The exceptional arc
endpoints have zero marginal mass and cannot be charged by any plan.

\subsection{Why the special matchings are forced}

For a special pair of colors zero and one with squared distance
\eqref{score}, use as comparison the simplex with all squared edges
one except for $01$, whose squared length is $1-\eta\psi(t)\psi(s)$.
For barycentres every tuple on these two rows has point cost at least
$F(1-\eta\psi(t)\psi(s))$ by Lemma~\ref{simplex}. Equality forces
every compared edge to agree and the two points to lie on the same
side of the midpoint, up to null sets. Tuples outside all these
distinguished pairs of rows cost at least $F(1)$, with equality only
when all edges have length one.

The diameter assertion uses the same lower bounds with
$F(u)=u^{\alpha/2}$. First use only the edge $01$. One obtains
a second bound of the same form from edge $02$ and from each
copy of that edge. Each bound treats a tuple outside its designated
pairs as costing at least $F(1)$, since its tested edge has length
at least one.

In each bound the possible saving from a special pair of rows
is at most the largest integral of $G(\psi(t),\psi(s))$ over a
partial matching of their prescribed measures, where $G$ is from
Lemma~\ref{simplex}. The bound is independent for different special
pairs, since their rows in the two tested colors are disjoint.
The maximizing height coupling matches the largest heights down to
exhaustion of the smaller measure. To see this write
\[
             G(x,y)=\int_0^x\int_0^y G_{st}(u,v)\,dv\,du .
\]
For each upper rectangle the paired mass is at most the smaller
of the masses of its two upper intervals. Ordered matching attains
all these bounds. Since $G_{st}>0$, equality forces all bounds
by continuity of the tails, as the height laws have no atoms.
The paired height measure is therefore unique. Matching on the
same side of the midpoint realizes this bound by symmetry. It is
unique under the side condition: the ordered height matching is a
graph in either direction on the matched portions, and these portions
exhaust both sides of each selected height range of the appropriate
marginal. The side and height together determine each point.

In the solutions constructed from $\xi\in\mathcal G_b$, every special
triple uses this matching in colors zero and one and the identical
parameter in color two and its copies as in color one. Thus all
barycentre bounds are attained. For diameter costs the remaining
squared edges on a matched tuple equal $1-\eta\psi(s)$, no larger
than $1-\eta\psi(t)\psi(s)$. Hence all diameter bounds are attained
as well. Every ordinary alternative in the barycentre construction
has all edges one. In the diameter construction the edges between
distinct original colors are one. An edge between copies of color
two may be shorter if the row is special, leaving the diameter one.

Conversely equality for a barycentre plan forces the ordered special
matches, equality on the edges from one to two and its copies, and
ordinary allowed tuples everywhere else. For diameter, any triple
matched in its $01$ pair must have diameter less than one, so all
the other rows must be its special partners. The bounds from $02$
and each copy attain the same integrated minimum. They therefore
force the same ordered matches and parameters as for $01$. Outside
these special tuples all pairs of labels must be incident because
the diameter is one. For the resulting ordinary alternative, all
necessary relative translations are forced. In fact none of its
pairs from distinct original colors can share a special pair of
labels, by uniqueness of the meeting. Each copy of color two is
fixed by its pairs with zero and one. This also handles the reduced
edge between two copies of a special row when those rows are used
in an ordinary alternative. Thus the equations already solved
describe every optimizer.

\begin{proof}[Conclusion of Theorem~\ref{straight}]
The affine fibre correspondences are continuous on the compact
graph by the summability argument following \eqref{newtests}.
The private coordinates give the same conclusion for the
barycentres themselves. This proves the homeomorphisms. To make the
change small insert $n$ zero coordinates at the beginning of every
$\xi$, as in Theorem~\ref{whole}. For tests supported on those
coordinates use the reference choice of affine functions. All
remaining tests keep the assigned choices for the shifted graph.
Each fixed test eventually uses the reference data. The uniform
derivative bounds on the row densities give convergence in any
fixed finite number of derivatives. The solutions converge uniformly
to the reference solution in the weak topology for each fixed
objective, by summability and continuity on each finite list of rows.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{arc}]
Use in Theorem~\ref{straight} the closed graphs on the Cantor
sets and on the segments constructed in Corollary~\ref{onecurve}.
For the single segment, after choosing this graph, take $w$ in
each color to be the density at parameter zero. This replaces
the reference choice $h_j=0$ for the arclength construction alone.
The private coordinates change, preserving every intercolor distance
and recovery of the parameters. The singleton fibre at zero therefore
gives uniqueness for the three uniform arclength measures.
Conversely the graph of \eqref{barycentre} is compact over a compact
parameter cube for these continuous data, by the plan description
and compactness. The same is true for diameter costs. The diameter
test for a fibre in any compatible metric on measures gives the
$G_\delta$ assertion as before.
\end{proof}

\begin{theorem}[Parallel mixture segments]\label{parallel}
In Theorem~\ref{straight} even the signed directions of variation
can be fixed independently of the prescribed graph.
There exist smooth densities $a$ and smooth signed densities
$h_0,\ldots,h_m$ of integral zero on the first curve
such that
\[
               a+t h_0+\sum_{i=1}^m x_i h_i,
             \qquad 0\le t,x_i\le1,
\]
is a strictly positive probability density and the following holds
with the other inputs fixed. At the origin all inputs may be uniform
in arclength and there is a unique solution.
For every $\mathcal G$ and every $\epsilon>0$, some
$0<t,\rho<\epsilon$ realize $\mathcal G$ by
$x=\rho b$, $b\in B$, at this fixed $t$.
The value of $\rho$ can be common to all the graphs for a given
$\epsilon$. In particular, in a single affine two-parameter family
all $G_\delta$ subsets of the unit interval occur as uniqueness sets
on parallel segments, arbitrarily close to a unique optimum.
\end{theorem}
\begin{proof}
In the Hausdorff space of nonempty compact subsets of $B\times Q$
consider the subspace $\mathcal H$ of sets projecting onto $B$.
This space is compact. Indeed finite nets give total boundedness
of the hyperspace, and the limit of a Cauchy sequence is the set
of subsequential point limits by compactness. Surjectivity onto
$B$ is closed under this convergence. We allow arbitrary fibres
at this stage. For $E\in\mathcal H$ put
\[
                   L(E,b)=\overline{\operatorname{conv}}E_b.
\]
This family has closed graph. For each finitely supported integer
direction the maximum on $L(E,b)$ is the same as on $E_b$ and is
upper semicontinuous jointly in $(E,b)$, by compactness.
These maxima characterize membership by separation.

As in Corollary~\ref{onecurve}, put Cantor sets $C_n$ in
$(2^{-n-1},2^{-n})$, each mapping continuously onto
$\mathcal H$ by $t\mapsto E(t)$. Write $J_n$ for insertion of $n$
leading zeros in $Q$ and use the continuous map
$R_n(x)_i=\min(1,2^n x_i)$. For $t\in C_n$ prescribe the fibre
\[
                           J_n L(E(t),R_n(x)).
\]
Use $\{0\}$ at $t=0,1$ and interpolate by Minkowski combinations on
each complementary interval in $t$, at fixed $x$. The result is
a closed graph with nonempty convex fibres on the $(m+1)$-cube.
For sequences in one fixed gap this follows by taking limits at
both endpoints in the compact cube $Q$, with the appropriate
weights. Along distinct gaps the two endpoints tend to the same
parameter, so closedness on the prescribed set and convexity give
the assertion. At zero the inserted coordinates force convergence
to zero. Apply Theorem~\ref{straight} once to this graph,
using the densities at the origin for the arclength construction.
For every large $n$ take $t\in C_n$ with $E(t)=\mathcal G$
and $\rho=2^{-n}$. The fibre at $(t,\rho b)$ is $J_n\mathcal G_b$,
as required. Use the segments from Corollary~\ref{onecurve} for
the last assertion.
\end{proof}

\subsection{All limits of unique barycentres}

There is a distinction between realizing a convex set of minimizers
and making every one of its points a limit of unique minimizers along
the same one-dimensional variation. The next construction does both
simultaneously in every interval.

\begin{theorem}[Every optimizer is a limit of unique optimizers]\label{dense}
In Corollary~\ref{arc} the segment can be chosen with the following
properties. Write $K(t)$ for the entire optimal set.
\begin{enumerate}
\item The optimizer is unique outside a countable union of disjoint
null Cantor sets. In every nonempty open subinterval, every nonempty
compact metrizable convex set occurs, up to affine homeomorphism,
as $K(t)$ for continuum many $t$.
\item For every full Lebesgue measure subset $D$ of the uniqueness
parameters and every $t$, $K(t)$ is the set of all weak limits of the
unique optimizers at parameters in $D\setminus\{t\}$ tending to $t$.
In particular there is no continuous selection on any interval
of positive length.
\end{enumerate}
These assertions hold for the same segment for all the indicated
weights and exponents, and also for the minimizing joint plans.
The segment can be arbitrarily short in any prescribed $C^r$ norm of
densities. For the separate diameter construction the conclusions
hold for the optimal plans. For the entire variations of
Theorem~\ref{whole} one can take the limits in total variation
for the plans and, in the diagonal realization, for their diagonals.
\end{theorem}

\begin{proof}
Use on $Q$ the metric induced by the norm
$\|x\|_*^2=\sum_i 2^{-i} x_i^2$. It gives the product topology.
We first describe one assignment of compact convex sets to an interval.
Let $C\subset(0,1)$ be an affine copy of the middle-thirds Cantor
set. Choose a Hausdorff-continuous surjection $L:C\to\mathcal K$
with each value repeated continuum many times. Use the surjection
of Corollary~\ref{onecurve} composed with projection on the odd digits
in a binary labelling of $C$. On $C$ prescribe $L(t)$.
The minimum-norm point $a(t)$ of $L(t)$ is unique by strict convexity
and continuous by compactness and Hausdorff convergence.

On each bounded gap $(u,v)$ of $C$ with endpoints in $C$ prescribe
a singleton, moving continuously from $a(u)$ to $a(v)$ and visiting
a finite $(v-u)$-net of each of $L(u),L(v)$ along a polygonal path in
their convex hull. Visit the net points in the open gap.
On the two outer intervals interpolate the corresponding endpoint
choice to zero at $0,1$. The graph is closed. Indeed along any one
gap the endpoint limits are the specified choices, while along
distinct gaps tending to $t\in C$ both endpoint sets converge to
$L(t)$. By convexity the swept hulls are then at vanishing distance
from $L(t)$. Conversely, at each $t\in C$ there are distinct gaps
with both endpoints tending to $t$, by the Cantor construction.
Every point of $L(t)$ is approached by the chosen nets.
Continuity on the gaps allows the approximating points to be taken
from any prescribed dense parameter set there.

Enumerate a countable base of open subintervals and in each in turn
place such a $C_n$ disjoint from all previous ones, possible by
nowhere density. Use a separate copy of the construction in each
coordinate block of $Q^\N$, identified with $Q$ by rearrangement.
At each $t$ take the product of the indicated sets. This graph is
closed and its fibres are convex. At most one factor at a time
is nonsingleton. At $t\in C_n$ all other factors are continuous
singletons at $t$ in the sense that all choices converge to their
values there, by compactness and closedness. Approximating the $n$th
value on gaps from a full measure subset of the complement of the
union of the Cantor sets thus approximates the entire point in
product topology. The same assertion at a singleton is immediate.

Apply Theorem~\ref{straight} and the arclength choice at zero from
Corollary~\ref{arc}. The homeomorphism of graphs transports precisely
these limits. An interval supporting a continuous selection could
contain no nontrivial fibre in its interior, which is impossible.
Restricting to a short initial segment and rescaling proves the
norm assertion. Applying Theorem~\ref{whole} to the same graph gives
the total variation version.
\end{proof}

\end{document}